\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[letterpaper,margin=1.15in,headheight=14pt]{geometry}
\usepackage{booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\definecolor{ink}{HTML}{153D5A}
\definecolor{accent}{HTML}{8B3F18}
\tikzset{
  puncture/.style={circle,draw=ink,line width=.9pt,fill=white,inner sep=0pt,
    minimum size=5.5pt},
  strand/.style={ink,line width=1.1pt,line cap=round,line join=round},
  direction/.style={postaction={decorate},decoration={markings,
    mark=at position #1 with {\arrow{Stealth[length=2mm,width=1.6mm]}}}}
}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{
  pdftitle={The shortest closed geodesic with at least k self-intersections},
  pdfauthor={Yao Xu},
  pdfcreator={},pdfproducer={},
  pdfsubject={Sharp length bounds on hyperbolic surfaces}}
\ifdefined\pdfomitinfodict
  \makeatletter
  \immediate\pdfobj{<< /Title(\@pdftitle) /Author(\@pdfauthor) /Subject(\@pdfsubject) >>}
  \pdftrailer{/Info \the\pdflastobj\space 0 R}
  \makeatother
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\arcosh}{arcosh}
\DeclareMathOperator{\Area}{Area}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\deposit}{10.5281/zenodo.25859047}

\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\tr}{tr}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\title[Shortest closed geodesics with prescribed self-intersections]
  {The shortest closed geodesic with at least\\ $k$ self-intersections}
\author{Yao Xu}
\thanks{Independent researcher. ORCID \href{https://orcid.org/0009-0002-9474-642X}{0009-0002-9474-642X}.
  \copyright\ Yao Xu. Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\date{}

\begin{document}
\begin{abstract}
We prove Shen's conjecture on the minimum length of a primitive
closed geodesic with at least $k$ self-intersections, as the complete
orientable finite-type hyperbolic surface varies. For every positive
integer $k$ this minimum is $2\arcosh(2k+1)$. A corkscrew on the
thrice-punctured sphere attains it with exactly $k$ crossings.
We prove the lower bound for $3\le k\le1750$, completing the known
ranges. Through $k=59$, area estimates leave two surfaces on which
we can enumerate the ways a short geodesic crosses a triangulation,
even as the metric varies. For $60\le k\le1750$ we record each crossing by
the two times the geodesic passes through it. We bound how many
such pairs fit on a torus by estimating their separation and counting
separately the crossings caused by winding around cusps and short
geodesics. Both arguments use exact finite computations.
\end{abstract}
\maketitle

\section{Introduction}

How short can a closed geodesic be if it crosses itself at least $k$ times
and we may vary both the surface and its metric? We show that the
minimum is attained on the thrice-punctured sphere. There a loop
that winds $k$ times around one cusp and once around another in
the opposite sense gives a closed geodesic of length
\[
                        L_k=2\arcosh(2k+1).
\]
The $k$ crossings of this corkscrew give the upper bound. The task
is to rule out shorter examples on every surface.

Throughout, a hyperbolic surface is a connected, complete, orientable
surface of finite type without boundary and of constant curvature $-1$.
We consider primitive closed geodesics, parametrized with their least
positive period. We write $i(\gamma)$ for the number of unordered
pairs of distinct parameters with the same image. Thus a point visited
$m$ times contributes $\binom{m}{2}$. Following the threshold
convention of Basmajian, Parlier and Vo \cite[\S\S1--2]{BPV}, set
\[
 M_k=\inf\bigl\{\ell_X(\gamma)\colon X\text{ a hyperbolic surface},
 \ \gamma\text{ a primitive closed geodesic on }X,\ i(\gamma)\ge k\bigr\}.
\]
Write $E_k$ for the same infimum with $i(\gamma)=k$. Shen
\cite[\S1]{Shen} opens with the question for exactly $k$ crossings,
then defines the global $M_k$ using at least $k$ just before
equation~(1). We prove both formulations of his Conjecture~1.1.

\begin{theorem}\label{thm:main}
For every integer $k\ge1$ one has
\[
                 M_k=2\arcosh(2k+1).
\]
In each case a corkscrew geodesic on the thrice-punctured sphere
attains the minimum with exactly $k$ self-intersections. The minimum
with the constraint $i(\gamma)=k$ is therefore the same.
\end{theorem}

The two formulas are equivalent when asserted for all $k$. Indeed,
$M_k=\inf_{N\ge k}E_N$ and $L_N$ increases with $N$, so
$E_N=L_N$ for all $N\ge k$ gives $M_k=L_k$. Conversely,
$M_k\le E_k\le L_k$ by the corkscrew example, so $M_k=L_k$
forces $E_k=L_k$.

In particular every global minimizer for the threshold $k$ has
exactly $k$ crossings, since $L_{k+1}>L_k$. This conclusion concerns
the global problem. On a given surface the corresponding question
asks whether the shortest geodesic with at least $k$ crossings
always has exactly $k$. Parlier claimed this in \cite{Parlier} and
withdrew the paper, identifying missing quadrilateral cases in
\S3. Our argument uses no such assertion.

\subsection{Previous results}
Hempel, Nakanishi and Yamada obtained universal lower bounds for
nonsimple geodesics independently \cite[\S2]{BasCollar}.
Yamada's sharp bound gives $M_1=2\arcosh 3$ \cite{Yamada}.
For the global problem with exactly $k$ crossings,
Basmajian proved existence of a minimum, gave logarithmic bounds
and computed the length of the corkscrew for every $k$
\cite[Corollary~1.4, Theorem~1.6 and (29)]{Bas}.
Shen and Wang obtained the leading asymptotic $2\log k$ \cite{SW}.
On a fixed cusped surface, Vo proved that threshold minimizers have
exactly $k$ crossings for all sufficiently large $k$, with a cutoff
depending on the surface \cite{Vo}. Basmajian, Parlier and Vo proved
global minimality of the corkscrew for sufficiently large $k$,
with $k\ge10^{13350}$ in the revised version
\cite[Theorems~1.1 and~5.6]{BPV}.

For $n>1750$ we use only the exact-count conclusion $E_n=L_n$
of Shen's Theorem~1.3 \cite{Shen}. For $k=2$ Shen proves the
threshold formula directly \cite[Theorem~1.2]{ShenTwo}.
There is some overlap with the estimates of
\cite[\S5]{Shen} near the upper end of our calculation. For example,
the one-visit case with a short return in Corollary~5.6 there already
includes $k=1750$. We discuss the numerical margin in
Section~\ref{sec:overlap}.

On a pair of pants, Baribaud minimized length for a prescribed
number of strings, the arcs cut out by the seams \cite{Baribaud}.
Parlier, Vo and Xu use this comparison to give finite candidate sets
for the crossing problem \cite[Theorem~5.4 and \S5.3]{PVX}. They also
prove the exact crossing count of threshold minimizers on pants
through $k=4$ \cite[Corollary~5.5]{PVX}.

\subsection{Plan of proof}
It remains to establish the lower bound \emph{over all surfaces}
for $3\le k\le1750$. The supporting-surface reduction of
Basmajian, Parlier and Vo \cite[\S3 and Corollary~5.5]{BPV}
gives a filling curve of length at least $\pi c$ on a surface
of Euler characteristic $-c$. How much this restricts the topology
depends on the size of $L_k$.

\begin{enumerate}
\item For $3\le k\le5$, the inequality $L_k<2\pi$ leaves only the
thrice-punctured sphere and the once-punctured torus. We choose a
marking of the torus adapted to a shortest simple geodesic. Two
recurrences give integer lower bounds on return matrices, uniform
even as the metric degenerates. The resulting word calculation in
Sections~\ref{sec:edges}--\ref{sec:finite} treats both surfaces
through $k=59$. For related finite word bounds in a different
length problem see Huang \cite[\S\S5.1 and 5.3]{Huang}.
\item From $k=6$ on, area alone leaves more topologies.
For $6\le k\le19$ we bound the number of edges shared by cusp
faces and the flux across those edges. For $20\le k\le59$ we
omit two sides of every disc from the area estimate and bound the
remaining contribution by cutting along arcs dual to long edges.
The key cases leave at most two strands in annuli.
\item For $60\le k\le1750$ we use thick and thin arcs as in
\cite[\S\S2--4]{Shen}. We count crossings by packing pairs of
parameters and by bounding winding inside cusp and collar visits.
The two counts interact because a visit with many self-crossings
allows us to shorten the parameter circle before packing. An interval
calculation chooses the thickness level from the visit lengths.
\end{enumerate}

Section~\ref{sec:replay} describes the Lean proofs of the estimates
and the smaller word enumeration, and the separate exact Python
calculations. We give the geometric arguments leading to these
calculations in the course of the proof.

\smallskip\noindent\textit{Remark on the ideal pair of pants.}
The reduction of Parlier, Vo and Xu and Vo's lists \cite{VoData}
already give the ideal-pants minima through $k=7$. Indeed, let all
three cuff lengths tend to zero in the comparison of any given
competitor with the fixed finite set. Lengths converge and a finite
minimum commutes with the limit. Represent the peripheral generators
$a,b$ by $\left(\begin{smallmatrix}1&2\\0&1\end{smallmatrix}\right)$
and $\left(\begin{smallmatrix}1&0\\-2&1\end{smallmatrix}\right)$,
using inverses for capital letters. Taking the least absolute trace
of the products in the seven lists gives $6,10,14,18,22,26,30$.
Our proof treats the sphere independently of these data.

\section{Reduction to a filling curve}\label{sec:area}

We first discard the parts of the surface that the curve does not
need. On the surface that remains, area controls the topology and
the way a lift approaches a cusp controls winding.

A curve \emph{fills} a surface if the components of its complement
are discs and once-punctured discs. Equivalently, it meets every
essential simple closed curve. Here essential excludes null-homotopic
and peripheral curves, and also boundary-parallel curves on a surface
with geodesic boundary. We use that a primitive geodesic realizes the
geometric self-intersection number of its class, with the multiplicity
convention above. See \cite[\S2]{BPV} and \cite[\S2.1]{Mondal}.

\begin{lemma}\label{lem:area}
For every primitive nonsimple closed geodesic $\gamma$ there is a
primitive filling geodesic $\eta$ on a finite-area hyperbolic surface
$S$ such that
\[
 i(\eta)=i(\gamma),\qquad \pi(-\chi(S))\le\ell_S(\eta)\le\ell(\gamma).
\]
\end{lemma}

\begin{proof}
Pass to the convex core to remove any funnels. Whenever there is an
essential simple closed geodesic disjoint from $\gamma$, cut along it
and keep the component containing $\gamma$, as in Figure~\ref{fig:support}.
Repeat as long as such a cut is possible. Each cut decreases $3g-3+n$,
where $n$ counts cusps and boundary components, while preserving the
length and crossings of $\gamma$. The curve stays primitive since
a power in the cut surface would give a power in the original one.

Replace the geodesic boundaries by cusps using the boundary-shortening
theorem \cite[Theorem~2.1 and \S3]{BPV}. In the resulting metric let
$\eta$ be the geodesic in the same class and put $L=\ell_S(\eta)$.
Then $L\le\ell(\gamma)$, and geometric intersection numbers are
unchanged, so $i(\eta)=i(\gamma)$ and $\eta$ fills $S$.
One can also see the latter assertion from a regular neighborhood of
the curve. Any boundary circle that bounds neither a disc nor a
once-punctured disc on its complementary side would yield an essential
disjoint curve.

Cut $S$ along $\eta$. A disc face lifts to the upper half-plane, and a
once-punctured disc face lifts to a parabolic cylinder with its cusp at
infinity. In both models the vector field $-y\partial_y$ has hyperbolic
norm one and divergence one. By the divergence theorem the area of
each face is at most its perimeter. For a cusp, first truncate by a
horocycle and let its length tend to zero. Each edge occurs twice in
the sum of the perimeters, even if both sides belong to the same face.
Gauss--Bonnet now gives
\[
             2\pi(-\chi(S))=\Area(S)\le 2L.
\]
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \x in {0,5.25,10.5}{
  \begin{scope}[xshift=\x cm]
   \ifdim\x pt=5.25pt
    \draw[fill=ink!5,draw=accent,thick] (0,0) ellipse (1.66 and .91);
   \else
    \fill[ink!5] (0,0) ellipse (1.98 and 1.53);
   \fi
   \ifdim\x pt=0pt
    \draw[accent,thick,dashed] (0,0) ellipse (1.66 and .91);
    \node[puncture] at (-.48,1.18) {};
    \node[puncture] at (.48,-1.18) {};
   \fi
   \ifdim\x pt=10.5pt
    \node[puncture,draw=accent] at (0,1.09) {};
    \node[accent,right] at (.07,1.09) {new cusp};
   \fi
   \draw[strand] (0,0)
    .. controls (-.75, .77) and (-1.36,.63) .. (-1.36,0)
    .. controls (-1.36,-.63) and (-.75,-.77) .. (0,0)
    .. controls (.75,.77) and (1.36,.63) .. (1.36,0)
    .. controls (1.36,-.63) and (.75,-.77) .. (0,0);
   \foreach \u in {-.85,.85} \node[puncture] at (\u,0) {};
  \end{scope}}
 \draw[-{Stealth},thick] (2.12,0) -- (3.44,0) node[midway,above] {cut};
 \draw[-{Stealth},thick] (7.07,0) -- (8.39,0) node[midway,above] {shrink};
 \node at (0,-1.84) {$\gamma$ on $X$};
 \node at (5.25,-1.84) {Retained component};
 \node at (10.5,-1.84) {$\eta$ on $S$};
\end{tikzpicture}
\caption{A figure eight on a four-punctured sphere, schematically.
Cut along the dashed curve and keep the side containing the figure
eight. Replacing its boundary by a cusp leaves one puncture in
each complementary region. The small rings denote punctures.}
\label{fig:support}
\end{figure}

Henceforth a counterexample at $k$ will mean a primitive filling
geodesic $\eta$ on such an $S$, with
\begin{equation}\label{eq:counter}
 i=i(\eta)\ge k,\qquad \pi c\le L=\ell_S(\eta)<L_k,\qquad c=-\chi(S).
\end{equation}
Every failure of the lower bound leads to one of these. For $k\le5$
we have $L_k\le 2\arcosh 11<2\pi$. Indeed
$\sum_{j=0}^{8}3.14^j/j!>22$, so $\cosh\pi>11$. This forces $c=1$,
leaving the thrice-punctured sphere and the once-punctured torus.

\subsection{Corkscrews and cusp winding}\label{sec:cusp}
A long excursion around a cusp can produce many crossings, as the
corkscrew illustrates. We first count its crossings, then bound how
far a counterexample could wind around any cusp.

In the upper half-plane normalize the primitive stabilizer of a
cusp at infinity to be generated by $P(z)=z+1$. For a determinant-one
lift of a deck transformation $A$, put $c_A=|A_{21}|$.
An axis of a lift of $\eta$ has finite endpoints, since the stabilizer
of a cusp is parabolic. If $A$ translates along this axis by one
period, its Euclidean diameter is
\begin{equation}\label{eq:diameter}
 W=\frac{\sqrt{\tr(A)^2-4}}{c_A}
\end{equation}
by the fixed point equation. Here $|\tr(A)|=2\cosh(L/2)$.

We use the collar lemma in the following form \cite[\S6.2]{BC}.
The open collars of half-width $\arsinh(1/\sinh\lambda)$ about
pairwise disjoint simple closed geodesics of lengths $2\lambda$ and
the open cusp neighborhoods bounded by horocycles of length two
are embedded and pairwise disjoint. At the normalized cusp the
horoball is $Y>1/2$ in coordinates $(X,Y)$.

\begin{lemma}\label{lem:cork}
On the thrice-punctured sphere let $P,Q$ run around two cusps with
$PQ$ peripheral. For $d\ge1$ the class $P^{-d}Q$ is primitive, has
length $L_d$ and has $d$ self-intersections.
\end{lemma}
\begin{proof}
Since the generators form a free basis and the second occurs only
once, the class is primitive. Take lifts of trace two. As the
parabolics have distinct fixed points,
$\tr(PQ)\ne2$ by multiplication, so $\tr(PQ)=-2$ and $c_Q=4$.
Consequently $|\tr(P^jQ)|=|2-4j|$, proving the length formula.

To count the crossings, draw the simple loop for $Q$ with a short
segment along the boundary of the annulus of the first cusp.
Replace that segment by a returning
arc adding $d$ turns in the indicated direction. Its endpoints in the
covering strip differ by less than $d+1$ periods. In a half-plane
model of this topological strip we can draw the arc as a semicircle
on the boundary line. It meets at most $d$ positive integer translates,
each at most once. Since the rest of the loop stays outside the
annulus, the geometric count is at most $d$ (Figure~\ref{fig:cork}).

For $d\ge2$ the axis has diameter $\sqrt{d(d+1)}$ by
\eqref{eq:diameter}. Its portion above $Y=1/2$ has horizontal span
$\sqrt{d(d+1)-1}>d$. It meets its first $d$ positive translates
there. This portion parametrizes one visit to the embedded open cusp
annulus. Indeed the lift of any connected visit remains in one
horoball, and the whole closed geodesic cannot lie there. Distinct
positive translates give distinct pairs of parameters in this visit.
For $d=1$ the nonperipheral class cannot be simple on this sphere.
This proves the lower count in all cases.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.42cm,y=1cm,font=\small]
 \foreach \sgn in {-1,1}{
  \begin{scope}[yscale=\sgn]
   \draw[strand] (2.5,0) .. controls (1.65,2.55) and (-2.85,2.55) .. (-2,0)
     .. controls (-1.35,1.95) and (2.15,1.95) .. (1.5,0)
     .. controls (1.05,1.35) and (-1.45,1.35) .. (-1,0)
     .. controls (-.72,.84) and (.73,.84) .. (.73,0);
   \draw[strand] (2.5,0) .. controls (3.04,1.62) and (4.72,1.62) .. (4.72,0);
  \end{scope}}
 \draw[strand,direction=.53] (-2,0)
    .. controls (-2.85,2.55) and (1.65,2.55) .. (2.5,0);
 \draw[strand,direction=.46] (4.72,0)
    .. controls (4.72,1.62) and (3.04,1.62) .. (2.5,0);
 \node[puncture] at (0,0) {};
 \node[puncture] at (3.7,0) {};
 \node[ink,above] at (0,.08) {$P^{-4}$};
 \node[ink,above] at (3.7,.08) {$Q$};
 \foreach \x/\j in {-1/1,1.5/2,-2/3,2.5/4}{
   \fill[accent] (\x,0) circle[radius=1.7pt];
   \node[accent,right=1pt,font=\scriptsize] at (\x,0) {$\j$};}
\end{tikzpicture}
\caption{The corkscrew geodesic for $k=4$, drawn schematically with
the third cusp at infinity. Follow the arrows around the two punctures in
opposite senses. The returning arc crosses itself at the four
numbered points.}\label{fig:cork}
\end{figure}

\begin{lemma}\label{lem:cap}
In a counterexample, at every cusp and for every conjugate $A$
representing $\eta$ one has
\[
 c_A^2\ge32,\qquad W<\frac{4k+2}{\sqrt{32}} .
\]
\end{lemma}
\begin{proof}
Whenever $B$ moves $\infty$, one has $c_B\ge4$. The traces of
$P^jB$ have spacing $c_B$ and one has absolute value at most $c_B/2$.
All have absolute value at least two by discreteness and torsion-freeness.

Let $g$ join $\infty$ to $A\infty$. Suppose it crosses a translate
$Bg$. The finite points $B\infty,BA\infty$ straddle $A\infty$ on
the real line. For two distinct finite endpoints the determinant
identity reads
\[
 |U\infty-V\infty|=\frac{c_{U^{-1}V}}{c_U c_V}.
\]
Putting $a=c_A$, $b=c_B$, $d=c_{BA}$ gives
\[
 \frac a{bd}=|B\infty-A\infty|+|A\infty-BA\infty|
 \ge\frac4{ab}+\frac4{ad}.
\]
Thus $a^2\ge4(b+d)\ge32$.

Otherwise $g$ projects to a simple returning arc. Its stabilizer
is trivial, since no nonidentity element fixes both parabolic points
or interchanges them. Truncate the two ends of the arc at a small
cusp neighborhood and close along the horocycle, ending upstairs at
the $A$-translate of the starting point. Thus a regular neighborhood
of the cusp and arc is a pair of pants carrying both $P$ and $A$.
Its other boundaries cannot be essential, since $\eta$ fills. They
must cut off discs or once-punctured discs on the outside, as the
subgroup carried on the inside is nonelementary. A disc on either
boundary would leave a cyclic image of the pants group. Hence both
ends are cusps and $S$ is the thrice-punctured sphere.

In this case the arc separates the two other cusps. One choice of
closing paths gives a peripheral generator $Q$ around one of them.
Changing the horocyclic paths gives $P^aQP^b$, $a,b\in\ZZ$, so
$A$ is conjugate to $P^jQ$. Choose the direction of $P$ so that
$PQ$ is peripheral, reversing the sign of $j$ if necessary.
The cases $j=0,1$ are peripheral. If $j<0$ apply Lemma~\ref{lem:cork}
with $d=-j$. If $j>1$, write $P^jQ=P^{j-1}(PQ)$ and apply it to
the generators $P^{-1},PQ$ with $d=j-1$. Either way $i=d$ and
$L=L_d\ge L_k$, a contradiction. This leaves only the crossing
case. The diameter bound follows from \eqref{eq:diameter} and
$|\tr(A)|<4k+2$.
\end{proof}

We now have the equality examples for all $k$ and two restrictions
on a shorter curve, one on its supporting surface and one on its
cusp excursions. We begin with the two surfaces allowed below
length $2\pi$.

\section{Lengths and crossings from edge words}\label{sec:edges}

On the thrice-punctured sphere and the once-punctured torus we can
read both length and crossing number from the same sequence of
edges. The metric enters the length calculation through three shear
factors, while the crossing test uses only the turns between edges.

\subsection{Turns and shears}
Choose an ideal triangulation by two triangles with three distinct
sides each. On either surface the dual spine is a theta graph with
vertices $0,1$ and three edges labelled $0,1,2$. What distinguishes
the surfaces is the cyclic order of the edges. On the torus the
orders agree at the two vertices, and on the sphere they are
opposite, giving one and three boundary circuits respectively when
we thicken the graphs.

Once we straighten the ideal arcs in the hyperbolic metric, a lifted
geodesic determines a reduced path in the dual tree, since it cannot
cross a lifted side twice. A period of a closed geodesic therefore
gives a cyclically reduced edge word of even length, the vertices
alternating at each step. Conversely, a nonperipheral reduced
cycle represents a geodesic with that cyclic word, by uniqueness of the
reduced cycle in its free homotopy class on the spine.

We give the frame convention for the shear calculation, cf.\
\cite[\S3]{CM}. At a crossing of a side, choose upper half-plane
coordinates in which that side has endpoints $0,\infty$ and the
opposite vertex of the previous triangle is $-1$. Write $q^2$ for the
opposite vertex of the triangle just entered, with $q>0$. Reversing
the crossing changes coordinates by $z\mapsto-q^2/z$. Thus $q=q_e$
depends only on the unoriented edge $e$.

Put
\[
 D(q)=\operatorname{diag}(q,q^{-1}),\qquad
 U=\mat{1}{1}{0}{1},\qquad V=\mat{1}{0}{1}{1}.
\]
The two possible next frames, expressed in the current one, are
\begin{equation}\label{eq:steps}
 D(q)U\colon z\longmapsto q^2(z+1),\qquad
 D(q)V\colon z\longmapsto \frac{q^2z}{z+1}.
\end{equation}
The images of $0,\infty$ are the endpoints of the exit side, and the
image of $-1$ is the remaining vertex. A step consists of the shear
of the crossed edge followed by the turn at its arrival vertex.
Choose the cyclic order so that $U$ takes an edge to its successor
and $V$ to its predecessor. Use the order $(0,1,2)$ at vertex zero,
reversing it at vertex one only on the sphere.

Multiplying the steps in traversal order gives the holonomy in the
initial frame. For length $L$ the product has positive trace
\begin{equation}\label{eq:trace}
                         t=2\cosh(L/2).
\end{equation}
A cusp circuit always turns the same way, so its product is triangular,
with diagonal entries the product of its shear factors and the
reciprocal of that product. Parabolicity forces the product of the
factors to be one. On the sphere each pair of edges forms a cusp
circuit, so $q_0=q_1=q_2=1$. On the torus the single cusp circuit
uses every edge twice, so $q_0q_1q_2=1$.

\subsection{A crossing test}\label{sec:cross}
Two geodesic lifts cross precisely when their endpoints alternate on
the circle at infinity. To see why their dual paths must then share
an edge, observe that a dual edge separating disjoint paths corresponds
to an ideal side separating their endpoints, while two paths meeting
only at a vertex would need four incident edges at a trivalent vertex.
The common path is connected since it lies in a tree. A shared
infinite tail would force
a common endpoint at infinity, since the successive separating sides
leave every compact set and their nested forward intervals shrink to
one ideal point. Thus crossing lifts have a finite common segment.

\begin{lemma}\label{lem:strip}
Orient both paths along their maximal common segment. Their lifts
cross if and only if the turns of the first path into and out of the
segment are opposite.
\end{lemma}

\begin{proof}
Thicken the common segment to an oriented strip as in
Figure~\ref{fig:strip}. At each end the two paths use different
branches. Equal turns of the first path put its exterior branches
on the same side of the strip, while opposite turns put them on
opposite sides. Thus the four branches alternate around the strip
precisely in the latter case. The four subtrees beyond them lie in
disjoint intervals at infinity in the same cyclic order, proving
the criterion independently of all the intermediate turns.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.93cm,y=0.82cm,line cap=round]
\foreach \offset/\sign/\name in {0/1/Equal turns,7/-1/Opposite turns}{
 \begin{scope}[xshift=\offset cm]
  \draw[fill=black!4,draw=black!35,rounded corners=3pt] (-1.6,-.46) rectangle (1.6,.46);
  \draw[black!45,densely dotted] (-1.6,0) -- (1.6,0);
  \draw[accent,thick,dashed] (-2.32,-.86) -- (-1.5,-.25)
    .. controls (-.55,-.25) and (.55,{-\sign*.25}) .. (1.5,{-\sign*.25})
    -- (2.32,{-\sign*.86});
  \draw[white,line width=3pt] (-1.5,.25)
    .. controls (-.55,.25) and (.55,{\sign*.25}) .. (1.5,{\sign*.25});
  \draw[ink,very thick,-{Stealth[length=2mm]}] (-2.32,.86) -- (-1.5,.25)
    .. controls (-.55,.25) and (.55,{\sign*.25}) .. (1.5,{\sign*.25})
    -- (2.32,{\sign*.86});
  \node[font=\small] at (0,-1.15) {\name};
 \end{scope}}
\end{tikzpicture}
\caption{The shared segment thickened to a strip. The solid path is
oriented from left to right. The cyclic order of the four branches
decides whether the lifts cross.}\label{fig:strip}
\end{figure}

To find the turn at the far end of the strip, we compare binary
sequences. For a cyclic word $w$ of length $N$, read both $w$ and
its reversal from vertex zero. Each occurrence of an edge in either
reading gives a \emph{passage}. Record its directed edge (initial
vertex and label), the turn entering that edge, and the next $N$
turns starting with the turn leaving the edge. Encoding $U$ by one
and $V$ by zero, read the last list of $N$ bits as a binary integer,
most significant bit first, retaining the period length even for
leading zeros.

For each directed edge compare the passages entering by $U$ with
those entering by $V$. Let $C(w)$ be the total number of pairs in
which the integer for the $U$ passage is strictly smaller than that
for the $V$ passage.

\begin{proposition}\label{prop:count}
For the edge word of a primitive closed geodesic $\eta$,
$C(w)=2i(\eta)$.
\end{proposition}
\begin{proof}
An unordered pair of preimages of a crossing gives a pair of
intersecting lifts modulo simultaneous deck transformations.
Conversely such lifts meet once and project to an unordered pair of
preimages. Primitivity makes one traversal a fundamental period of
the stabilizer of each lift.

Choose one of the two directions of their common segment.
The readings of the paths along that direction determine two
passages at the first common edge, with different entering turns.
Conversely a chosen directed lifted edge determines the unique
translate of each passage through it. Different entering turns
ensure that this edge begins their common segment, and the first
disagreement of the outgoing lists gives the turn at its other end.
It occurs within $N$ turns because the last bits repeat the entering
turns. By Lemma~\ref{lem:strip}, the paths cross precisely when
the passage entering by $U$ turns $V$ there,
giving the smaller integer. Thus each crossing is counted in both
directions of the segment, including each pair at a multiple point.
\end{proof}

The word thus fixes the crossing count even when the shear factors
vary. It remains to control how small the trace can become.

\section{Return matrices on the punctured torus}\label{sec:torus}

On the sphere the shear factors are already fixed. On the torus
we obtain a uniform lower bound for the trace by choosing the marking
first and then grouping steps between successive visits to a
distinguished edge.

\subsection{Choosing the marking}
Here $c$ denotes a shear parameter. Choose a shortest essential
simple geodesic $\alpha$ and a shortest
simple geodesic $\beta$ meeting $\alpha$ once. Of the two simple
classes meeting both once, let $\delta$ be the shorter geodesic,
breaking ties arbitrarily. Existence of the minima follows from
finiteness of the length spectrum below any bound, with multiplicity.
Write $x,y,z$ for the positive traces of $\alpha,\beta,\delta$.

\begin{lemma}\label{lem:domain}
There is a labelling in which $\alpha,\beta,\delta$ are the two-edge
cycles $12,20,01$, respectively, and the shear factors have the form
\begin{equation}\label{eq:reduced}
 (q_0,q_1,q_2)=(c/b,1/c,b),\qquad
 1\le b\le c,\qquad c^2\le 1+b^2,\qquad xbc=1+b^2+c^2.
\end{equation}
\end{lemma}

\begin{proof}
The simple classes on a punctured torus correspond to primitive
integer slopes up to sign. Two classes meet once precisely when their
vectors form a basis, and the two completions have slopes the sum and
difference of these basis vectors \cite[\S2]{Minsky}. The three
two-edge cycles of the theta spine have just this form. Collapsing
the edge common to two of them gives a basis, and their suitably
oriented sum gives the third. A homeomorphism of the punctured torus
induces the integral basis change, with one basis vector reversed
if necessary to obtain the prescribed third class.
We may choose either orientation of the surface, and hence the
cyclic order $(0,1,2)$ at both vertices.

Our minimizing choices give $x\le y\le z$. Take positive-trace lifts
$A,B$ of the holonomies of $\alpha,\beta$ based at the intersection.
The two completions have holonomies $AB$ and $AB^{-1}$. Both have
positive trace, since their half-traces are
\[
  \cosh u\cosh v\ \pm\ \cos\theta\,\sinh u\sinh v
\]
for the half-lengths $u,v$ and the angle $\theta$ of the intersecting
axes. As $B+B^{-1}=yI$, the sum of the two traces is $xy$, so $2z\le xy$.

Put $b=q_2$ and $c=1/q_1$. The cusp equation gives $q_0=c/b$.
For adjacent labels $e,f$ in positive order, the trace of the
two-edge cycle is $q_eq_f+q_e/q_f+(q_eq_f)^{-1}$ by
\eqref{eq:steps}. Thus
\[
   x=\frac{1+b^2+c^2}{bc},\qquad y=bx,\qquad z=cx.
\]
Substituting in $x\le y\le z$ and $2z\le xy$ gives
\eqref{eq:reduced}.
\end{proof}

\subsection{Blocks between visits to edge zero}

The word of a filling geodesic contains a zero, since an alternating
word on $1,2$ follows $\alpha$. Each zero begins a block consisting
of that zero and the $n\ge1$ alternating nonzero labels up to the
next zero. Denote it by $(n,s)$, where $s\in\{1,2\}$ is its first
nonzero label. For instance $(3,2)$ denotes $0212$. The matrix of a
block includes the turn from the last label toward zero.

\begin{lemma}\label{lem:root}
A filling geodesic admits a cyclic choice of first block with odd $n$.
\end{lemma}
\begin{proof}
The geodesic crosses $\alpha$. The corresponding lifts have a maximal
common segment, necessarily an entire gap of alternating nonzero
labels, since the lift of $\alpha$ alternates between $1$ and $2$.
The turns into and out of the segment are from zero to the first
label and from the last label to zero. As the cyclic orders agree at
both vertices, these turns are opposite precisely when the two labels
agree. By Lemma~\ref{lem:strip} they are opposite, so $n$ is odd.
\end{proof}

\subsection{The uniform estimate}

To compare blocks entry by entry, put $H=\operatorname{diag}(c/b,1)$
and express every block matrix $M$ in the common frame $H^{-1}MH$.
This conjugates the full product and hence preserves its trace.
Define two sequences by
\begin{equation}\label{eq:rec}
 F_0=0,\quad F_1=1,\qquad \lambda_0=b,\quad\lambda_1=c,
 \qquad u_{j+2}=xu_{j+1}-u_j.
\end{equation}
Use the recurrence for $F_j$ on $j\ge0$ and for $\lambda_j$ in both
directions on $\ZZ$. In particular $\lambda_{-1}=xb-c=(1+b^2)/c$.

\begin{proposition}\label{prop:blocks}
The normalized block matrices $M_{n,s}$ are given in
Table~\ref{tab:matrices}. Every entry is bounded below by the integer
obtained by making the substitutions
\begin{equation}\label{eq:replace}
                F_j\longmapsto j,\qquad
                \lambda_j\longmapsto \max(1,|j|).
\end{equation}
The resulting integer matrices dominate the identity entrywise.
\end{proposition}

\begin{table}[ht]
\caption{Normalized returns to edge zero. Even gaps have $m\ge1$ and
odd gaps have $m\ge0$.}\label{tab:matrices}
\centering
\begin{tabular}{@{}ccc@{}}
\toprule
Gap length $n$ & $M_{n,1}$ & $M_{n,2}$\\
\midrule
\addlinespace[3pt]
$2m$ & $\displaystyle\mat{F_m}{F_{m+1}}{F_{m-1}}{F_m}$
     & $\displaystyle\mat{F_m}{F_{m-1}}{F_{m+1}}{F_m}$\\
\addlinespace[8pt]
$2m+1$ & $\displaystyle\mat{\lambda_{m+2}}{\lambda_{m+1}}{\lambda_{m+1}}{\lambda_m}$
       & $\displaystyle\mat{\lambda_{1-m}}{\lambda_{-m}}{\lambda_{-m}}{\lambda_{-m-1}}$\\
\addlinespace[3pt]
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Let $E_s$ be $H^{-1}$ times the step from edge zero toward $s$,
and let $P_s$ be the step from $s$ toward $3-s$. Thus
\[
 E_1=H^{-1}D(c/b)U,\qquad E_2=H^{-1}D(c/b)V,\qquad
 P_1=D(1/c)U,\qquad P_2=D(b)V .
\]
Direct substitution of \eqref{eq:reduced} gives
\[
 E_1P_1P_2=\mat{x}{-1}{1}{0}E_1,\qquad
 E_2P_2P_1=\mat{0}{1}{-1}{x}E_2 .
\]
Increasing $n$ by two inserts $P_sP_{3-s}$ immediately after $E_s$.
The matrices in the table obey the resulting left-multiplication
rule by \eqref{eq:rec}. To initialize the two parities,
multiplication of the steps gives
\begin{align*}
 M_{1,1}&=\mat{xc-b}{c}{c}{b},&
 M_{1,2}&=\mat{c}{b}{b}{xb-c},\\
 M_{2,1}&=\mat{1}{x}{0}{1},&
 M_{2,2}&=\mat{1}{0}{x}{1}.
\end{align*}
These agree with the table.

Since $x\ge2$, the successive differences of $F_j$ start at one
and never decrease. Hence $F_j\ge j$. For the other sequence,
take either $u_j=\lambda_j$ or $u_j=\lambda_{-j}$ for $j\ge0$.
In both directions $u_0=b$ and $u_1=v$, where
\[
 v\in\{c,(1+b^2)/c\},\qquad v\ge b\ge1,\qquad
                  b(x-2)v=1+(v-b)^2 .
\]
The inequality and identity follow from \eqref{eq:reduced}.
By induction $u_{j+1}\ge u_j$ for $j\ge0$. In particular
$u_{j+1}\ge v$, and the second differences satisfy
\[
       u_{j+2}-2u_{j+1}+u_j=(x-2)u_{j+1}\ge 1/b .
\]
Summing twice and using $v-b\ge0$ gives, for $j\ge2$,
\[
 u_j\ge b+\frac{j(j-1)}{2b}
     \ge \sqrt{2j(j-1)}\ge j .
\]
The initial values give the remaining cases, and substitution in
Table~\ref{tab:matrices} proves the last assertion as well.
\end{proof}

The integer matrix for a block now depends only on the gap length
and the first nonzero label. This removes the metric parameters
from the search.

\section{The two word enumerations}\label{sec:finite}

We turn the trace bound into a finite test for short curves on
both surfaces. The torus blocks are ready, and runs of like turns
give the corresponding blocks on the sphere.

On the thrice-punctured sphere both types of turn occur, since a
constant turn sequence follows a cusp circuit. Rotate to the start
of a run of $U$'s and label its starting vertex and edge zero,
fixing the other labels by the cyclic order. The turn word is a product
of blocks $U^aV^d$ with $a,d\ge1$. Since all shears are one,
the block matrix is exactly
\begin{equation}\label{eq:sphere}
                   U^aV^d=\mat{1+ad}{a}{d}{1}.
\end{equation}
Recover the edge sequence one turn at a time by \eqref{eq:steps},
using opposite cyclic orders at the two vertices. Closure means that
we return to the initial vertex and the initial edge label, so the
number of turns is even and the next label is zero.

On the torus use the blocks of Section~\ref{sec:torus}, starting with
an odd gap. Their concatenation closes when it has even edge length,
since the last block already turns toward zero. For either surface
let $T$ be the trace of the product of the integer block matrices,
given by \eqref{eq:sphere} or by \eqref{eq:replace}. All entries are
nonnegative, so entrywise lower bounds persist under multiplication.
Consequently
\begin{equation}\label{eq:comparison}
                         T\le t=2\cosh(L/2).
\end{equation}

\begin{lemma}[Finite calculation]\label{lem:finite}
For every closed word $w$ in either description with the indicated
initial block, and for $D=78$ or $238$,
\begin{equation}\label{eq:certificate}
           T<D\quad\Longrightarrow\quad 2C(w)+2\le\max(10,T).
\end{equation}
\end{lemma}
\begin{proof}
Since the integer matrices dominate the identity entrywise, $T$
dominates the trace of every block and every prefix. At a prefix
matrix $P$ of trace $p<D$, including the empty prefix $P=I$,
enumerate the following extensions.
\begin{itemize}
\item On the sphere take $a,d\ge1$ with
$ad\le\floor{(D-1-p)/P_{11}}$. The trace increases by at least
$P_{11}ad$.
\item On the torus take $1\le n\le2\floor{(D-1)/p}+3$ with either
starting label, requiring $n$ odd for the first block. Each new
diagonal entry of the block is at least $\floor{n/2}-1$, so a
larger $n$ forces the new trace to be at least $D$.
\end{itemize}
Discard an extension if its trace reaches $D$. For a surviving
extension, exceeding the depth in the last column of
Table~\ref{tab:count} counts as a failure. Test \eqref{eq:certificate}
whenever the word closes, then extend it whether closed or open.
We keep all rotations, reversals and powers that meet the initial
block conditions.

\begin{table}[ht]
\caption{Nonempty prefixes below trace $D$. Depth counts blocks.
The larger search includes the smaller one.}\label{tab:count}
\centering
\begin{tabular}{@{}rlrrr@{}}
\toprule
$D$ & Surface & Prefixes & Closed prefixes & Maximum depth\\
\midrule
78 & Thrice-punctured sphere & 1274 & 194 & 4\\
78 & Once-punctured torus & 14238 & 7202 & 38\\
238 & Thrice-punctured sphere & 11852 & 1907 & 5\\
238 & Once-punctured torus & 261913 & 131621 & 118\\
\bottomrule
\end{tabular}
\end{table}

The enumeration succeeds, including the depth tests. This covers
arbitrarily long words because a violation would have failed either
at its final block or at an earlier prefix. Section~\ref{sec:replay}
describes the smaller calculation certified in Lean and the larger
one in exact integer arithmetic with two crossing tests on every
closed prefix.
\end{proof}

\begin{proposition}\label{prop:one}
For $3\le k\le59$ there is no counterexample with $c=1$.
In particular Theorem~\ref{thm:main} holds for $k=3,4,5$.
\end{proposition}
\begin{proof}
Use $D=78$ through $k=19$ and $D=238$ thereafter. A counterexample
would give $T\le2\cosh(L/2)<4k+2\le D$. But
$2C(w)+2=4i+2\ge4k+2>10$ by Proposition~\ref{prop:count}, contrary
to Lemma~\ref{lem:finite}. For $k=3,4,5$ the reduction forces
$c=1$ and Lemma~\ref{lem:cork} supplies equality.
\end{proof}

\section{Cutting along arcs dual to edges}\label{sec:dual}

For $6\le k\le59$ only larger supporting surfaces remain. To sharpen
the area bound we need to know how many edges can border specified
faces. Cutting across these edges also tells us how many strands can
still cross outside discs.

Take the multiple points of $\eta$ as vertices and the intervening
geodesic segments
as edges. A \emph{side} means an incidence of an edge with a cut-open
face, so that each edge has two sides even if these belong to the
same face. A cusp face is a once-punctured disc. Every disc face
has at least three sides, since a geodesic monogon or bigon cannot
lift to the hyperbolic plane.

Mark one interior point in each of any $r$ chosen disc faces and
regard these marks as punctures for the topological argument only.
We retain the original metric for lengths and intersections. Write $h=c+r$.
Choose $M$ edges for which both incident faces are marked discs or
cusp faces. Draw a dual arc to each chosen edge, crossing its interior
once and running to the marked points or cusps in the two incident
faces. Use disjoint spokes in each cut-open face. Both ends of an
arc may run to the same puncture.

\begin{lemma}\label{lem:dual}
The dual arcs are essential and pairwise nonparallel. We have
$M\le2h$. If $M\ge2$ and $M=2h-j$ with $0\le j\le2$, cutting along
the arcs after truncating all punctures gives $h-j$ discs and
possibly some annuli. Counting only arc sides, each disc uses at
least four sides and the total remaining allowance is $2j$ sides.
A disc with $2p$ sides contains at most $\binom p2$ crossings.
\end{lemma}
\begin{proof}
In the universal cover of the original surface, each complementary
region is convex, being an intersection of open half-planes.
A lift of a cusp determines a unique region containing a sufficiently
deep horoball, and each lift of an auxiliary point belongs to a
unique region. A lifted dual arc connects two different regions,
separated by the line containing its edge. Thus it is essential.
Parallel arcs could be lifted with the same endpoints, by filling
in auxiliary punctures and fixing the endpoints in the homotopy.
They would connect the same pair of regions. The intersection of
the closures of adjacent regions in the plane is a single edge.
It is convex, lies in the separating line and cannot continue past
a vertex where another line crosses. Hence the two edges would
coincide.

Assume $M\ge2$. Since the pieces have total Euler characteristic
$M-h$, there are at least $M-h$ discs. Each piece has a positive
number of arc sides by connectedness. This number is even because
the truncation circles miss $\eta$, so the arc sides account for
exactly the strand endpoints of $\eta$. No closed strand remains
since the one curve meets the cuts. A two-sided disc would give
parallel arcs or would
glue to itself along its only cut, isolating a component with just one
cut. Thus $4(M-h)\le2M$. When $M=2h-j$, one disc more than $M-h$
would use at least $4(M-h)+4$ sides. This is possible only for $j=2$
and would use all sides while giving the wrong Euler characteristic.
All remaining pieces therefore have Euler characteristic zero and
are annuli. Subtracting the four sides required by each disc leaves
$2j$ sides. Finally the $p$ strands of a disc lift to geodesic
segments in the plane. They are embedded and any two meet at most
once. This counts branch pairs even at multiple points.
\end{proof}

Near the upper bound for $M$, the few sides left after accounting
for the discs limit how many strands the annuli can contain. We
first use this observation with at most one auxiliary puncture.

\section{Cusp faces and flux for six to nineteen crossings}\label{sec:flux}

For $6\le k\le19$ we sharpen the area estimate by keeping track of
which sides border cusps. Only $c=2$ remains by
Proposition~\ref{prop:one} and \eqref{eq:counter}, since
$L_{12}<7.83$ and $L_{19}<8.72<3\pi$. These comparisons follow
from the exponential series at $3.915$ and $4.36$, whose sums
through degrees $12$ and $14$ exceed $50$ and $78$, respectively.

\subsection{Side counts}
Let $m$ count edges incident to cusp faces on both sides. For a disc
face $F$ let $n_F$ count its sides bordering cusp faces.
\begin{lemma}\label{lem:sides}
For $c=2$ and $i\ge3$ one has $m\le3$. In a counterexample with
$c=2$ and $k\ge13$, one has $m\le2$ and $m+n_F\le4$ for every $F$.
\end{lemma}
\begin{proof}
With no auxiliary puncture choose the $m$ edges in
Lemma~\ref{lem:dual}. Then $h=2$, and $m=4$ would give only two
quadrilaterals and at most two crossings. This proves $m\le3$.

Now suppose $k\ge13$ in \eqref{eq:counter}. We will exclude
$M\ge2h-1$ first for the same system and then for the system obtained
by puncturing one $F$ and adding its $n_F$ edges, giving $h=3$.
At $M=2h$ there are
only $h$ quadrilaterals. At $M=2h-1$ either one of the $h-1$ discs
is a hexagon and the others quadrilaterals, or all are quadrilaterals
and there is one two-sided annulus. The disc-only cases give at
most four crossings.

The annulus has just one strand. If it joins the two boundaries,
its lifts to the covering strip have endpoints in the same order on
both boundary lines. Each pair can cross at most once, since the strip
develops into the plane and any meeting is transverse by primitivity.
The endpoint order thus precludes a crossing.

Otherwise both arc sides are on one boundary, so the other is an
untouched truncation circle. In the second system the first bound
$m\le2$ has already been proved, hence $M\ge5$ forces a cut at the
auxiliary puncture. The untouched circle therefore comes from an
original cusp in either system. The strand lifts to part of a semicircle
in the plane at this cusp, with monodromy translation by one up to sign.
Each self-crossing comes from a distinct positive integer translate
meeting this segment, hence from an integer less than the diameter $W$.
By Lemma~\ref{lem:cap},
\[
 W+2<(4k+2)/5+2<k.
\]
At most two additional crossings come from the quadrilaterals.
This contradicts $i\ge k$ and proves both assertions.
\end{proof}

\subsection{Flux across geodesic sides}
Put
\[
 G(u)=\arctan(\sinh u),\qquad H_h(u)=\frac{u}{\sqrt{1+u^2/h}}\quad(h>0).
\]
We return to the vector field in Lemma~\ref{lem:area}. Its outward
flux across a side of length $t$ in a cusp face is at most $2G(t/2)$.
Indeed, $-Y\partial_Y$ has zero flux across a vertical segment. On
a semicircle parametrized by arclength as
$(a+R\tanh s,R/\cosh s)$, its absolute normal component is
$1/\cosh s$, an even function decreasing on the positive half-line.
Its integral over an interval of length $t$ is largest on the
centered interval, giving the bound since $G'=1/\cosh$.

Since $G$ is concave on $[0,\infty)$, the flux across $n$ sides
of total length $u$, allowing padding by zeros, is at most
\begin{equation}\label{eq:flux}
 B_n(u)=2nG(u/(2n))\le H_{12n^2}(u)\quad(n>0),\qquad B_0(0)=0 .
\end{equation}
For the second bound use $G(v)\le v/\sqrt{1+v^2/3}$ for $v\ge0$.
Both sides vanish at zero and the derivative on the right is
$(1+v^2/3)^{-3/2}$. It dominates $G'$ because the terms through
degree six in $(1+\cosh(2v))/2$ give $\cosh^2 v\ge(1+v^2/3)^3$.

Let $a=6.28<2\pi$, $P(q)=\sqrt{a^2+q^2}$ and $R(q)=P(q)-a$.
The area $A$ of a disc of perimeter $q$ is at most $R(q)$ by the
hyperbolic isoperimetric inequality $A^2+4\pi A\le q^2$ applied to
the lifted face \cite[\S5]{BPV}. This also holds for the sums of
areas and perimeters of all discs, since $A_iA_j\le q_iq_j$ in
the cross terms.

Let $y$ be the total length of the $m$ edges incident on both
sides to cusp faces, and $x=L-y$. The total flux on their $2m$
sides is bounded by $C=2B_m(y)$. In the following calculations
all terminating decimals denote exact rationals.

\begin{proposition}\label{prop:twelve}
If $c=2$ and $i\ge3$ then $L>7.83$. Hence no counterexample
exists for $6\le k\le12$.
\end{proposition}
\begin{proof}
If $p$ is the total disc perimeter, then $p\ge x$ and the remaining
sides of cusp faces have length $2x-p$. By Lemma~\ref{lem:sides},
$m\le3$, so padding to three edges gives
\[
 4\pi\le R(p)+2x-p+12G(y/6)\le R(x)+x+12G(y/6)
\]
using $R'\le1$. Suppose $x+y\le7.83$. Put $w=x+P(x)$,
$z=7.83-x\ge y$ and $r=18.84-w$. Then $6<w<18$ and $r>0$.
We claim $2H_{108}(z)<r$. Squaring and using
$2wz=a^2+15.66w-w^2$ reduces this to
\[
 432(wr)^2+(r^2-432)(a^2+15.66w-w^2)^2>0.
\]
The seven coefficients in the basis $(w-6)^j(18-w)^{6-j}$ are
positive, as checked by expansion in \code{Area.lean}. Thus
$12G(y/6)\le2H_{108}(z)<3a-w$, giving $4\pi<2a$, a contradiction.
\end{proof}

\subsection{A separate estimate for each disc}
The preceding estimate pooled all the disc perimeters. To reach the
next cutoff we use the bound on $n_F$ before summing over discs.

Suppose $13\le k\le19$ in \eqref{eq:counter}. By
Lemma~\ref{lem:sides}, $m\le2$ and each disc has at most $n=4-m$
sides bordering cusp faces. Write $q$ for the perimeter of a disc
and $z$ for the total length of these sides. Assign the length
$r=(q+z)/2$ to that disc. An edge between discs thus contributes half its length
on either side, and an edge between a cusp and a disc contributes
its full length. Consequently $\sum r=x$ and $0\le z\le r\le x$.
Putting $D=B_n(z)$ for each disc, we obtain
\begin{equation}\label{eq:discs}
 4\pi\le C+\sum_{\text{discs}}\big(R(2r-z)+D\big).
\end{equation}

\begin{lemma}\label{lem:disc}
If $x+y\le8.72$, then for each of these discs
\[
 x\big(R(2r-z)+D\big)\le r(2a-C).
\]
\end{lemma}
\begin{proof}
Take $\alpha=\alpha_m$ with
$(\alpha_0,\alpha_1,\alpha_2)=(1.40,1.31,1.17)$.
We will use the three scalar inequalities
\begin{align}
 R(z)+H_{12n^2}(z)&\le\alpha z &&(0\le z\le8.72),\label{eq:scalar1}\\
 \alpha x+C &<2a &&(x,y\ge0,\ x+y\le8.72),\label{eq:scalar2}\\
 P(Q)+H_{432}(17.44-Q)&<3a &&(3\le Q\le17.44).\label{eq:scalar3}
\end{align}
With $x,y,z$ fixed, the difference between the two sides of the
lemma is convex in $r$, so it suffices to check $r=z$ and $r=x$.
At $r=z$ use \eqref{eq:scalar1} and \eqref{eq:scalar2}. At $r=x$
put $Q=2x-z$. If $Q\le3$ then $R'\le1/2$ on $[z,Q]$, giving
\[
 R(Q)+D\le R(z)+D+x-z\le\alpha x .
\]
If $Q\ge3$, group the $2m$ shared cusp sides with the $n$ sides
counted for this disc. Since $2m+n\le6$, concavity with further
padding by zeros gives
\[
 C+D\le B_6(2y+z)\le H_{432}(17.44-Q).
\]
Now \eqref{eq:scalar3} yields $R(Q)+D<2a-C$.

We detail the polynomial tests for the three estimates. For
\eqref{eq:scalar1} let $t=z/(P(z)+a)$. Then $R(z)=tz$,
$z(1-t^2)=2at$ and $0\le t\le0.53$ by the bound on $z$.
With $h=12n^2$, squaring after using $\alpha-t>0$ gives the
sufficient test
\[
 h((\alpha-t)^2-1)(1-t^2)^2+(2at(\alpha-t))^2>0 .
\]
For \eqref{eq:scalar2} the case $m=0$ is immediate. Otherwise
$C\le2H_h(y)$ for $h=12m^2$, and $2a>8.72\alpha$. Check
\[
 (2a-\alpha(8.72-y))^2(h+y^2)-4hy^2>0.
\]
For \eqref{eq:scalar3} take $u=17.44-Q$ and $d=432+u^2$.
Since $3a>u$ and $8a^2>Q^2$, two squarings reduce the claim to
\[
 ((8a^2-Q^2)d+432u^2)^2-36a^2\cdot432u^2d>0 .
\]
For each polynomial $p$ of degree $e$ on $[l,r]$, check positivity
of the coefficients of $(1+s)^e p((l+rs)/(1+s))$.
Equivalently, expand in the two distances from the endpoints as
in Proposition~\ref{prop:twelve}. Split the first interval at $0.30$
only for $m=2$, the second at $2$ for $m=1$ and at $4.36$ for
$m=2$, and the third at $10$. All coefficients are positive on
these subintervals. The expansions and reductions are certified
in \code{Constants.lean} and \code{Flux.lean}.
\end{proof}

Since $L<L_k<8.72$, summing Lemma~\ref{lem:disc} for $x>0$
gives $4\pi\le2a$ by \eqref{eq:discs}. If $x=0$ every disc has
zero perimeter and $C<2a$ already suffices. Both contradict
$a<2\pi$. This completes the proof through $k=19$.

\section{Strands in cyclic covers}\label{sec:annuli}

The next area estimate requires cuts that can leave two strands
in annuli. We bound their crossings here so that in
Section~\ref{sec:long} we can deduce how many crossings must lie
in discs. For both sections assume $20\le k\le59$ and
\eqref{eq:counter}, and use the following constants.
\begin{equation}\label{eq:ranges}
\begin{array}{c|rrc}
 k & a & b & \text{upper bound for } L_k\\ \hline
 20\text{--}21 &0&5&8.92\\
 22\text{--}35 &2&6&9.92\\
 36\text{--}42 &6&10&10.28\\
 43\text{--}59 &8&12&10.95
\end{array}
\end{equation}
For each last-column entry $l$ the sum of the series for
$\exp(l/2)$ through degree $18$ exceeds $4k+2$ throughout its row.
Thus $L<10.95<4\pi$ and by Proposition~\ref{prop:one} it suffices to
consider $c=2,3$.

\begin{proposition}\label{prop:annuli}
In the annuli of Lemma~\ref{lem:dual}, a single strand has at most
$k-b-1$ self-crossings. At most two strands in one or two annuli
account for at most $k-a$ crossings, including mutual intersections.
\end{proposition}

The boundary of a cut annulus need not be geodesic. By extending
lifted strands to complete lines we can use the length of a whole
collar visit, even when it extends beyond that annulus.

\subsection{Complete lines}
A core circle of a cut annulus is embedded in the original surface
after filling in the auxiliary punctures. If it is null-homotopic,
the annulus lifts to the plane, where there is no self-crossing and
two strands meet at most once. Otherwise the annulus lifts to the
cyclic cover of its core, carrying all its crossings with it.
A peripheral core gives a primitive parabolic generator, while an
essential nonperipheral core gives the primitive hyperbolic generator
of a simple closed geodesic. Cores from different annuli have disjoint or
identical geodesic representatives when nonperipheral.

In a parabolic cover take the width $W$ of a complete line to be
its Euclidean diameter in the normalization of Section~\ref{sec:cusp}.
In a hyperbolic cover with core length $2\lambda$, take $W$ to be
the length of its orthogonal projection onto the axis divided by
$2\lambda$. A lifted line cannot share an ideal endpoint with that
axis. In a discrete group two hyperbolic elements sharing one fixed
point share both, and then $\eta$ would follow the simple core.

Call the line \emph{returning} if its endpoints lie on the same
side of the axis, including all parabolic cases by convention.
A line crossing a hyperbolic axis is \emph{transverse}. Parametrize
the ideal boundary on either side by a real coordinate on which
the generator acts by adding one, using limiting axial projection in
periods in the hyperbolic case. The difference of the endpoint
coordinates has absolute value $W$. As Figure~\ref{fig:annulus}
illustrates, the endpoints of a return alternate with those of its
$j$th positive translate precisely for $j<W$. Each such translate
gives one self-crossing in the cylinder, so the count $n$ satisfies
$n<W\le n+1$. A transverse line has none.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round]
 \begin{scope}[x=2.83cm,y=1.69cm]
  \fill[ink!5] (-.15,-1) rectangle (2.68,1);
  \foreach \y in {-1,1} \draw[ink!55] (-.15,\y) -- (2.68,\y);
  \draw[black!55,densely dotted] (-.15,0) -- (2.68,0);
  \foreach \x in {.4,1.4,2.4}
    \draw[accent,thick] (\x,-1) -- (\x,1);
  \foreach \x in {0,1}{
   \begin{scope}[shift={(\x,0)}]
    \ifnum\x=0 \tikzset{lift/.style={strand}}
    \else \tikzset{lift/.style={strand,dashed}}\fi
    \draw[lift] (0,1) .. controls (.5,-.04) and (1,-.04) .. (1.5,1);
   \end{scope}}
  \foreach \x/\lab in {0/0,1/1,1.5/W,2.5/1+W}{
    \fill[ink] (\x,1) circle[radius=1.5pt];
    \node[above=2pt] at (\x,1) {$\lab$};}
  \filldraw[fill=ink,draw=white,line width=.6pt]
      (1.25,{1-.78*5/9}) circle[radius=2.6pt];
  \node[below=4pt] at (1.265,-1) {Lifts in the strip};
 \end{scope}
 \draw[-{Stealth},thick] (7.94,0) -- (9.5,0)
    node[midway,above] {$\bmod\,1$};
 \begin{scope}[xshift=11.66cm]
  \fill[ink!5,even odd rule] (0,0) circle (1.86) (0,0) circle (.42);
  \foreach \r in {.42,1.86} \draw[ink!55] (0,0) circle (\r);
  \draw[black!55,densely dotted] (0,0) circle (1.14);
  \draw[accent,thick] (144:.42) -- (144:1.86);
  \draw[strand] plot[domain=0:1.5,samples=181,variable=\u]
    ({360*\u}:{1.14+.72*(1-.78*(1-((\u-.75)/.75)^2))});
  \foreach \a in {0,180} \fill[ink] (\a:1.86) circle[radius=1.5pt];
  \filldraw[fill=ink,draw=white,line width=.6pt]
    (90:{1.14+.72*(1-.78*5/9)}) circle[radius=2.6pt];
  \node[below=4pt] at (0,-1.86) {Cyclic cover};
 \end{scope}
\end{tikzpicture}
\caption{A return of width $1<W<2$ and a transverse strand, shown
schematically. The dashed translate meets the solid return at the
dot, giving one self-crossing in the annulus. Two vertical lifts
meet the solid return, giving two crossings with the radial strand.
The dotted line projects to the core.}\label{fig:annulus}
\end{figure}

Two returning lines with counts $n\ge m$ give at most $2(m+1)$
mutual intersections. On the same boundary a translate of the
second interval must contain one of the first interval's two
endpoints, and there are at most $m+1$ choices per endpoint.
On opposite boundaries the lines are disjoint. A return and a
transverse line give at most $n+1$ meetings for return count $n$,
by placing one endpoint inside the return interval. For two
transverse lines of widths $W_1,W_2$ reversal of endpoint orders
on the two boundaries allows at most $1+\floor{W_1+W_2}$ translates.

These bounds apply to distinct cyclic orbits of lines. If two
strands correspond to the same orbit, all their crossings are
already among the self-crossings of one complete line in the cover.
This also holds for different annuli having the same core class,
using the same cyclic cover. A given pair of points on the
parametrized complete line determines just one pair of parameters
modulo the primitive period of $\eta$, so it cannot account for
two different crossings.

\subsection{Length in standard collars}
Use the open collars and cusp neighborhoods of
Section~\ref{sec:cusp}. A complete line meeting its designated strip
or horoball supplies a visit of $\eta$ to that neighborhood, of
length denoted by $2u$. Distinct orbits for the same core supply
different visits. Indeed two lifts of the same visit to a fixed strip
or horoball differ by a deck transformation preserving it, hence by a
power of its generator. Thus visits charged to distinct orbits have
disjoint parameter interiors for equal or disjoint core classes.

For a return with $n\ge1$ we have
\begin{equation}\label{eq:cosh-width}
 \cosh u\ge W>n .
\end{equation}
In a cusp, $W>1$ implies entry into $Y>1/2$ and $\cosh u=W$.
For a hyperbolic core put $s=\sinh\lambda$. If the closest distance
to the axis is $d$, the axial half-span satisfies
$\sinh(\lambda W)=1/\sinh d$. Thus $W>1$ implies entry into the
standard collar. For such a return and for a transverse line the
respective visit formulas are
\begin{equation}\label{eq:standard}
 \cosh u=\frac{\sinh(\lambda W)}s\ge W,
 \qquad
 \sinh u=\frac{\cosh(\lambda W)}s .
\end{equation}
Here the inequality is convexity of $\sinh$ on $[0,\infty)$.

To derive the formulas, use hyperboloid coordinates
$(\cosh d\cosh x,\cosh d\sinh x,\sinh d)$ with axial projection $x$
and signed distance $d$. Up to reflections and translations the
return at minimum distance $d>0$ has coordinates
$(\cosh d\cosh t,\sinh t,\sinh d\cosh t)$.
A transverse line at angle $\theta$ has coordinates
$(\cosh t,\cos\theta\sinh t,\sin\theta\sinh t)$.
The limiting absolute ratio of the second to the first coordinate
is $\tanh(\lambda W)$, giving $1/\cosh d$ and $|\cos\theta|$,
respectively. The collar boundary has third coordinate of absolute
value $1/s$. Substituting $t=u$ gives \eqref{eq:standard}.

\subsection{Integer consequences}
All return counts satisfy
\begin{equation}\label{eq:anncap}
 32n^2\le(4k+2)^2.
\end{equation}
For a cusp this follows from Lemma~\ref{lem:cap}. Since $\eta$
fills, a return to a hyperbolic core must be accompanied by a
separate transverse visit of half-length $v$. We can therefore use
$1\le s\sinh v\le s\cosh v$.
For $w\ge2$,
\begin{equation}\label{eq:sinhwidth}
 2\sinh(\lambda w)\ge4\sinh^2(\lambda w/2)\ge w^2s^2
\end{equation}
by convexity. For $n\ge2$ apply this with $w=W$ to get
$n^2\le2\cosh u\cosh v<4k+2$, since $u+v\le L/2$. We use the
relaxed bound $n^2\le4k+3$, which implies \eqref{eq:anncap}
and includes $n=0,1$.

For two transverse lines of a single annulus in distinct cyclic
orbits put $p=\floor{W_1+W_2}$. With $u,v$ their half-lengths,
\[
 \sinh(\lambda(W_1+W_2))
 \le2\cosh(\lambda W_1)\cosh(\lambda W_2)=2s^2\sinh u\sinh v .
\]
Thus $p^2\le8k+5$ by \eqref{eq:sinhwidth} when $p\ge2$, and
trivially otherwise. For two distinct returning orbits with counts
$n\ge m\ge1$, \eqref{eq:cosh-width} gives
\[
 nm+\sqrt{(n^2-1)(m^2-1)}\le\cosh(u+v)<2k+1.
\]

\begin{proof}[Proof of Proposition~\ref{prop:annuli}]
Write $x_+=\max(0,x)$. The following integer tests use the four
rows of \eqref{eq:ranges}. Each of $n,m,p$ need only range from
zero to $42$, by its indicated square bound and $k\le59$.
\begin{enumerate}
\item For $n$ satisfying \eqref{eq:anncap} check $n+b+1\le k$.
For each such $n$ test every $m\le n$ satisfying
\[
 nm\le2k+1,\qquad (n^2-1)_+(m^2-1)_+\le(2k+1-nm)^2 .
\]
Then $n+3m+2\le k-a$. The conditions hold also when $m=0$.
This bounds the two self-counts plus at most $2(m+1)$ mutual
intersections. It covers separate annuli with just one return each.
\item For $n^2\le4k+3$ check \eqref{eq:anncap} and $2n+1\le k-a$.
This bounds one return with a transverse line in the same annulus.
\item For $p^2\le8k+5$ check $1+p\le k-a$, covering two transverse
lines in the same annulus.
\end{enumerate}
The tests pass by \code{annular\_counts} in \code{Annular.lean},
and the preceding observations cover the other configurations,
including a trivial core or a single orbit.
\end{proof}

Thus even when two strands remain in annuli, the discs must
account for at least $a$ crossings. With just one such strand
they must account for at least $b+1$.

\section{Long edges and the area bound}\label{sec:long}

We will omit the two longest sides of each disc from the area
estimate. If too many long sides remain, the cuts of
Section~\ref{sec:dual} leave so few strands in annuli that
Proposition~\ref{prop:annuli} forces many crossings into discs.
This will limit the contribution from those long sides.

Set
\[
 H(t)=H_{12}(t)=t/\sqrt{1+t^2/12}.
\]
By \eqref{eq:flux} a cusp face has area at most the sum of $H(t)$
over its sides. To get a bound for discs we first observe that a
triangle with a side of length $t$ has area at most $H(t)$.
Extend the ray from the midpoint of the side through the opposite
vertex to infinity. In the larger triangle with this ideal vertex
at infinity the field $-Y\partial_Y$ has zero flux on the vertical
sides, and the base contributes at most $B_1(t)\le H(t)$.

\begin{lemma}\label{lem:third}
A disc face of perimeter $q$ and third longest side $u$ has area
at most
\begin{equation}\label{eq:third}
 \sum_{\text{all but the two longest sides}} H(t)-(1-0.27q)_+u .
\end{equation}
\end{lemma}
\begin{proof}
Lift the face to its convex polygon in the plane and write the two
longest sides in boundary order as $AB,CD$. On either side of $AC$
form a fan, one from $A$ over the chain from $B$ to $C$ and the
other from $C$ over the chain from $D$ to $A$. Each remaining side
is now the base of one triangle. If the two longest sides are
adjacent, one fan is empty.

For small $q$ we can improve on $H(t)$ using a second upper bound $qt/4$.
In polar coordinates about the fan vertex, the smooth
radial field $\tanh(r/2)\partial_r$ has divergence one since
$\sinh r\tanh(r/2)=\cosh r-1$. Its radial sides contribute zero
flux. Every point of the base is within distance $q/2$ of the
fan vertex along the shorter boundary route, so the norm there
is at most $q/4$. Apply this bound to the side of length $u$ when
$1-0.27q>0$. As $3u\le q<4$,
\[
 H(u)\ge u(1-u^2/24)\ge u(1-0.02q).
\]
Subtracting $qu/4$ gives the asserted saving.
\end{proof}

\subsection{Ranks from dual arcs}
We count the sides still present in \eqref{eq:third} at each
length threshold. For a positive threshold $v$ call edges of length
at least $v$ long.
Let $N$ be their number and $d_F$ the number of long sides of a
disc face $F$, counting both incidences when necessary. Put
\[
 I(v)=N-\sum_{F\ \mathrm{disc}}\min(2,d_F).
\]
Thus $I(v)$ measures the excess over one long side per long edge
after the omissions. Mark the $r$ discs with $d_F\ge3$ and put
$h=c+r$. Select the long edges whose two incident faces are marked
discs or cusp faces. Writing $M$ for the number selected, we have
\begin{equation}\label{eq:selected}
 I(v)\le M-2r
\end{equation}
because each unselected long edge has at least one incidence at an
unmarked disc.

\begin{lemma}\label{lem:ranks}
One has $I(v)\le2c$ and the following lower bounds on $r$.
\[
\begin{array}{c|ccc}
 & I(v)\ge2c-2 & I(v)\ge2c-1 & I(v)\ge2c\\ \hline
 r\ \ge & a+2-c & b+2-c & k-c
\end{array}
\]
In particular $I(v)\ge j$ requires at least $2r+j$ long edges.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:dual} to the selected edges.
Since $M\le2h$, \eqref{eq:selected} gives $I(v)\le2c$.
In the three cases of the table we need only consider $M\ge2h-2$.
\begin{itemize}
\item For $M=2h$ there are $h$ quadrilaterals, so $i\le h$.
\item For $M=2h-1$ there are $h-1$ discs and two extra sides.
Either one disc is a hexagon, or the two sides belong to an annulus.
In all cases $i\le h-1+(k-b-1)$ by Proposition~\ref{prop:annuli},
since $k-b-1\ge2$.
\item For $M=2h-2$ there are $h-2$ discs and four extra sides.
If all four go to discs they add at most five crossings beyond one
per disc, the maximum coming from an octagon. If two go to discs
they add at most two, and there is only one annular strand.
Otherwise there are two annular strands in one or two annuli.
Thus $i\le h-2+(k-a)$ by Proposition~\ref{prop:annuli} and
$5\le k-a$, $a+1\le b$.
\end{itemize}
Use $i\ge k$ in these three bounds. The table follows from
\eqref{eq:selected}, as $k\ge b+2\ge a+2$.
\end{proof}

\subsection{Summing the side estimates}
Let $t_j$ be the largest positive threshold $v$ with $I(v)\ge j$,
or zero if none exists. Since the threshold uses a weak inequality,
positive maxima occur at edge lengths, whether or not $I$ is
monotone. Put
\[
 G=\sum_{F\ \mathrm{disc}}(1-0.27q_F)_+u_F
\]
for the total saving in \eqref{eq:third}, with $q_F$ and $u_F$ the
perimeter and third longest side of $F$. We have
\begin{equation}\label{eq:sum}
 2\pi c\le\sum_e H(\ell_e)+\sum_{j=1}^{2c}H(t_j)-G ,
\end{equation}
where $\ell_e$ denotes edge length. In fact the side sum before
subtracting $G$ counts each edge twice, then drops the two longest
sides of each disc. At threshold $v$ this leaves $N+I(v)$ long
incidences, bounded by $N+\sum_{j=1}^{2c}\mathbf{1}_{v\le t_j}$.
Multiply this inequality at each distinct positive edge length $v$
by $H(v)-H(v')$, where $v'$ is the next smaller distinct length
or zero, and add. The weights are nonnegative since $H$ is
increasing, proving \eqref{eq:sum}.

If Lemma~\ref{lem:ranks} requires $r\ge r_0$ when $I(v)\ge j$,
there are at least $2r_0+j$ edges of length at least $t_j$ for
$t_j>0$. Also
\begin{equation}\label{eq:saving}
 G\ge (r_0-0.54L)t_j .
\end{equation}
Indeed each of the $r$ marked discs at this threshold has third
side at least $t_j$ and their perimeters sum to at most $2L$.
The bound also holds when $t_j=0$.

\subsection{Groups of edges}
It remains to absorb the extra terms $H(t_j)$ in \eqref{eq:sum}.
Order the lengths decreasingly, padding with zeros to at least
$44$ entries. For $\alpha\ge1$ the function $\alpha s-H(s)$ is
nonnegative and nondecreasing. To include one extra term $H(t)$
with a group of $d$ edges of lengths at least $t$, use
\begin{equation}\label{eq:gain}
 H(t)\le d\big(\alpha t-H(t)\big)+C .
\end{equation}
Then the extra term and the $H$ values of the group total at most
$\alpha$ times the group's length plus $C$. The following triples
satisfy \eqref{eq:gain} for all $t\ge0$.
\[
\begin{array}{c|rrrr@{\qquad}rrrr}
\alpha&1&1&1&1&1.1&1.1&1.1&1.1\\
 d&1&9&13&27&1&5&9&10\\
 C&1.56&0.62&0.52&0.37&1.31&0.28&0.02&0
\end{array}
\]
Squaring reduces the check to
\[
 (d\alpha t+C)^2(12+t^2)-12(d+1)^2t^2\ge0.
\]
The certificates in \code{EdgeGain.lean} use nonnegative multiples
of $t^2(t-p)^2$, $t(t-p)^2$, $(t-q)^2$ and a constant for rational
$p,q$. The final entry follows directly from $H(t)\le t$.

\begin{proposition}\label{prop:middle}
There is no counterexample for $20\le k\le59$.
\end{proposition}
\begin{proof}
A rank bound $s$ for $t_j$ means that the $s$th longest edge has
length at least $t_j$, so a group for $t_j$ can end at or before
rank $s$. Take consecutive disjoint groups starting at the longest
edge, in the order of the thresholds. For unused edges use
$H(\ell_e)\le\alpha\ell_e$. We give the four cases for $c=2$,
using \eqref{eq:ranges}.
\begin{itemize}
\item For $20\le k\le21$ the rank bounds for $t_1,\ldots,t_4$
are $1,2,13,40$. Take $\alpha=1.1$ and sizes $1,1,10,10$.
The right side of \eqref{eq:sum} is at most $1.1L+2(1.31)<4\pi$.
\item For $22\le k\le35$ use ranks $1,6,15,44$, $\alpha=1.1$
and sizes $1,5,9,10$. We get at most $1.1L+1.31+0.28+0.02<4\pi$.
\item For $36\le k\le42$ the lower bounds on $r$ for $t_3,t_4$
are at least $10,34$. By \eqref{eq:saving}, $G\ge2t_3$ and
$G\ge2t_4$, so $H(t_3)+H(t_4)\le G$. The first two rank bounds
are $1,14$. Take $\alpha=1$ and sizes $1,13$, giving at most
$L+1.56+0.52<4\pi$.
\item For $43\le k\le59$ the lower bounds on $r$ for $t_2,t_3,t_4$
are at least $8,12,41$. Thus $G\ge\max(2t_2,5t_3,35t_4)$, so
$t_2+t_3+t_4\le G$ as $1/2+1/5+1/35<1$. Only $t_1$ needs a
group. Set $\alpha=1$, $d=1$ to get at most $L+1.56<4\pi$.
\end{itemize}
For $c=3$ we have rank bounds $1,2,3,4,13,40$ by
Lemma~\ref{lem:ranks}. Take $\alpha=1$ and sizes $1,1,1,1,9,27$.
This gives at most $L+4(1.56)+0.62+0.37<6\pi$.
Every case contradicts \eqref{eq:sum}.
\end{proof}

Together with the word calculation for $c=1$, the area estimates
now give the lower bound through $k=59$.

\section{Visits at two thickness levels}\label{sec:visits}

For $60\le k\le1750$ in \eqref{eq:counter} we bound the number
of crossings directly, without restricting $c$. We first estimate
how many crossings can occur in a cusp or collar. By measuring the
cost of short loops in an inner region by the length spent in a
larger outer region, we can use a single list of outer lengths
for several choices of the inner level.

\subsection{Cylinders and short loops}
At level $0<h\le1$ take the open cusp neighborhoods bounded by
horocycles of length $2h$ and, for each simple geodesic of length
$2\lambda$ with $s=\sinh\lambda<h$, the open collar
\[
                        s\cosh d<h
\]
where $d$ is signed distance to the core. These regions, which we
call \emph{cylinders}, have embedded and pairwise disjoint interiors.
Indeed, distinct simple geodesics shorter than $2\arsinh 1$ are
disjoint by the collar lemma. Since $\arcosh(1/s)<\arsinh(1/s)$,
our collars are narrower than the standard collars used in
Section~\ref{sec:annuli}.

\begin{lemma}\label{lem:shortloop}
Every noncontractible loop of length less than $2\arsinh h$ lies
wholly in one level-$h$ cylinder.
\end{lemma}
\begin{proof}
Based at any of its points the loop displaces a lift by less than
$2\arsinh h$. For a primitive parabolic the hyperbolic sine of half
the displacement at height $Y$ in our normalization is $1/(2Y)$.
For a primitive hyperbolic translation of length $2\lambda$ it is
$\sinh\lambda\cosh d$ at distance $|d|$ from the axis, by the
hyperboloid distance formula. Taking a nonzero power cannot lower
either displacement. In the hyperbolic case $2\lambda<2\arsinh1$
so the primitive geodesic is simple by Yamada's bound \cite{Yamada}.
Thus each point lies in the union of the cylinders. Connectedness
gives the assertion.
\end{proof}

A \emph{visit} is a component of the preimage of a cylinder in the
arclength circle of $\eta$. We call a visit at level one an outer
visit and denote its length by $T$. By convexity of the lifted
horoballs and strips about axes, each outer visit contains at most
one inner visit of length $t$ at a fixed level $h<1$.
Every visit is proper since $\eta$ is primitive and nonsimple.
There are only finitely many visits because the bounded length
spectrum is finite and the resulting finitely many analytic boundary
curves have isolated intersections with $\eta$. We use open visits
throughout, counting meetings on the boundary in the complement.

The winding $w$ of an inner visit is the absolute displacement of
its lifted endpoints along the cylinder in periods. In a cusp we
use horizontal displacement, and in a collar we use the difference
of the orthogonal axial projections divided by $2\lambda$. A visit
is transverse if it crosses a core and returning otherwise.

\subsection{Lengths and winding}
Fix $0<b\le2\arsinh h$ and write $r=b/2$. For a visit reaching
the inner level put
\[
 f(T)=\sqrt{\cosh^2(T/2)-1/h^2},\qquad
 V(T)=\min\{\max(1,f(T)),(h/r)f(T)\},
\]
\[
 U(T)=\min\{V(T),(2h/(3r))\cosh(T/2)\}.
\]

\begin{lemma}\label{lem:winding}
For every such visit,
\begin{equation}\label{eq:ratio}
 \cosh(t/2)\le h\cosh(T/2),\qquad \sinh(t/2)/h\le f(T).
\end{equation}
In particular $T\ge2\arcosh(1/h)$. One has $w\le V(T)$, and
$w\le U(T)$ for a transverse visit.
\end{lemma}
\begin{proof}
At a cusp the first inequality of \eqref{eq:ratio} is equality by
the semicircle parametrization. At a core the half-length identities
for endpoints on the same and opposite boundaries are respectively
\begin{equation}\label{eq:visit}
 \sinh(t/2)=\frac h s\sinh(\lambda w),\qquad
 \cosh(t/2)=\frac h s\cosh(\lambda w).
\end{equation}
Take the Lorentz product in the coordinates of
Section~\ref{sec:annuli}, with difference $2\lambda w$ in the axial
coordinates and $\cosh d=h/s$ at the endpoints.

To compare the two levels, observe that along a unit geodesic
the last coordinate satisfies $Z''=Z$.
For returns $Z=\pm A\cosh v$ with $v=0$ at the midpoint. For
transverse visits $Z=A\sinh v$ with $v=0$ at the core and $|A|\le1$
by unit speed there. The inner and outer boundaries have
$Z^2=h^2/s^2-1$ and $Z^2=1/s^2-1$, respectively. Thus the squared
ratio $\cosh^2(t/2)/\cosh^2(T/2)$ is, respectively,
\[
 \frac{h^2-s^2}{1-s^2},\qquad
 \frac{h^2-s^2(1-A^2)}{1-s^2(1-A^2)} .
\]
Both are at most $h^2$, which proves the first inequality of
\eqref{eq:ratio}. The second follows by squaring.

At a cusp $w=\sinh(t/2)/h$, and $r\le h$. At a core either
formula in \eqref{eq:visit} gives
$h\sinh(\lambda w)\le s\sinh(t/2)$. By convexity of $\sinh$ and
$\lambda<\arsinh h$, we have $rs\le h\lambda$ and
$0.88s\le\lambda$ (use $\sinh(0.88)<1$). The inequality
$\sinh(\lambda w)\ge\lambda w$ gives $w\le(h/r)f(T)$.
For $w\ge1$ use $\sinh(\lambda w)\ge w\sinh\lambda$ to get
$w\le\sinh(t/2)/h$. This proves the bound by $V(T)$.
For a transverse visit the outer projected displacement is at
least the inner one since projection along a line is monotone.
Thus $1.5\lambda w\le\cosh(\lambda w)\le s\cosh(T/2)$ by
\eqref{eq:visit} at level one. Here $\cosh u\ge1.5u$ follows from
the terms through degree four of the series. This proves the
bound by $U(T)$.
\end{proof}

\subsection{Counting inside visits}
For this and the next section use $i,j$ as visit indices and write
$i(\eta)$ for the total crossing number. Order the inner visits by
decreasing outer length. Denote the self-intersection count of
visit $i$ by $n_i$ and put $F_i=\floor{f(T_i)}$.

We use the same endpoint test as for complete lines in
Section~\ref{sec:annuli}, now applied to arcs. A returning visit of
winding $w$ has one self-crossing for every positive integer $j<w$,
while a transverse visit has none. Indeed in the covering strip a
lift is embedded, and two distinct lifts intersect precisely when
their ends alternate on the boundary. Geodesicity allows at most
one intersection, transverse by primitivity. For a return,
alternation with the $j$th translate means $0<j<w$ for positive
$j$. For a transverse arc the two endpoint orders agree for all
translates. Coincident endpoints on the boundary cannot give a
second intersection inside the strip.

\begin{lemma}\label{lem:self}
For each inner visit,
\begin{equation}\label{eq:cap}
 n_i\le\sinh(t_i/2)/h,\qquad
 n_i\le J_i:=\min\left\{F_i,\floor{\frac{4k+2}{\sqrt{32}}}\right\}.
\end{equation}
\end{lemma}
\begin{proof}
If $n_i>0$ then $w>1$ and the proof of Lemma~\ref{lem:winding}
gives $n_i<w\le\sinh(t_i/2)/h\le f(T_i)$. At a cusp apply
Lemma~\ref{lem:cap} to the complete line. At a core a returning
visit coexists with a transverse visit since $\eta$ fills.
Let $u,v$ be half the outer lengths of the return and transverse
visit, and $w_0\ge w$ the outer return winding. Then
$\sinh(\lambda w_0)=s\sinh u$ and $1\le s\cosh v$.
The linear and cubic terms give $\sinh z\ge0.8z^2$ for $z\ge0$.
Using $\lambda\ge0.88s$ we get
\[
 0.6w_0^2\le0.8\frac{\lambda^2}{s^2}w_0^2
 \le\sinh u\cosh v\le\cosh(u+v)<2k+1
\]
since $u+v\le L/2$. This gives the second cap as $k\ge60$.
\end{proof}

The packing argument will count one crossing for each intersecting
pair of visits. For $i<j$ let $e_{ij}$ count the remaining mutual
crossings, taking zero if the visits are disjoint. Put
$V_i=V(T_i)$ and $U_i=U(T_i)$.

\begin{lemma}\label{lem:pairs}
The excess $e_{ij}$ is bounded by the minimum $E_{ij}$ of the
following three integers.
\begin{equation}\label{eq:excess}
\begin{gathered}
 \floor{V_i+V_j},\\
 \max\{1+2F_j,F_i,\floor{U_i+U_j}\},\\
 \max\{1+2F_j,\floor{(T_i+T_j)\cosh(T_j/2)/1.76}\}.
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
For two visits in the same cylinder, fix a lift of the first and
translate a lift of the second through integer periods. The shifts
giving intersections lie in an open interval of length at most
$w_i+w_j$. Indeed, returns on opposite boundaries are disjoint,
while on the same boundary their endpoint intervals must overlap
without containment. For a return and a transverse arc the transverse
endpoint must be between the two return endpoints, and for two
transverse arcs the endpoint orders must disagree. This proves
the first bound since the excess is at most $w_i+w_j$ and visits
in different cylinders are disjoint.

Two returns give at most $2\ceil{w_j}$ intersections, by considering
which endpoint of the first lies between the endpoints of the second.
The excess is at most $1+2F_j$. A transverse arc and a return have
at most $\ceil{w_{\rm return}}$ crossings, so the excess is bounded
by the return's self-count. Since $F_i\ge F_j$, this proves the second
bound using $U$ in the transverse-transverse case. It also proves
the third when $j$ is returning. When $j$ is transverse,
$s\cosh(T_j/2)\ge1$, so $2\lambda\ge1.76/\cosh(T_j/2)$. Projection
onto the axis does not increase length, hence
$2\lambda(w_i+w_j)\le T_i+T_j$, proving the last bound.
\end{proof}

The outer lengths now control all self-crossings within visits
and all but one crossing per intersecting pair. We count the
remaining crossings on the parameter torus of Figure~\ref{fig:packing}.

\section{Packing pairs of parameters}\label{sec:packing}

Two crossings close in both parameters would give a short loop.
We use Lemma~\ref{lem:shortloop} to separate the parameter pairs,
then exploit that separation even after shortening the parameter
circle along a visit with many self-crossings.

Mark all crossings outside the open level-$h$ cylinders and one
crossing for each intersecting pair of distinct inner visits.
Optionally select one inner visit $I$ and omit every mark involving
it. For each remaining mark take both ordered pairs in the product
of two copies of the arclength circle. As before, we count pairs of
preimages. For example, a triple point with branches in three
different visits contributes a
crossing for each pair of those visits.

\begin{lemma}\label{lem:separation}
Distinct ordered marks have distance at least $b$ in the sum of
the circular distances. The two parameters of each mark are also
at least $b$ apart on the circle. If $I$ was selected and is longer
than $b$, both statements persist after shortening it to length
$b$ identically in both circles.
\end{lemma}
\begin{proof}
If two distinct ordered marks were at distance less than $b$,
the two shorter subarcs joining corresponding parameters would
make a loop of length less than $b$. This loop is noncontractible.
Otherwise the two segments would lift with the same endpoints
and hence would coincide,
contradicting transversality at the first mark. If one segment were
constant, the other would have to be constant as well, giving identical
ordered marks.

By Lemma~\ref{lem:shortloop} the entire loop lies in one inner
cylinder. Its first coordinates therefore belong to the same visit,
and likewise the second coordinates. These two visits must be
distinct by construction. There is only one mark for this pair
of visits, with order fixed by the first visit, a contradiction.

If the parameters of one mark were less than $b$ apart, the
shorter subarc would be a nonconstant geodesic loop of length less
than $b$. Such a loop is noncontractible, putting both parameters
in the same visit, again impossible.

Finally, since there is no marked coordinate in the interior of
a selected $I$, any path between marked coordinates that gets
shorter must traverse the entire shortened interval. It therefore
still has length at least $b$.
\end{proof}

\begin{lemma}\label{lem:packing}
If $X$ is the resulting circumference, the number of unordered
marks is at most
\begin{equation}\label{eq:K}
 K_b(X)=\floor{\frac{\floor{2X/b}\max(0,\floor{X/b}-1)}2}.
\end{equation}
\end{lemma}
\begin{proof}
There are no marks if $X<2b$. Otherwise lift each ordered parameter
pair $(s,t)$ to real numbers so that $s-t\in[b,X-b]$. This fixes
$s+t$ modulo $2X$, as illustrated in Figure~\ref{fig:packing}.
Group the lifts by the integer
$\floor{(s-t-b)/b}$, which runs from $0$ to at most $\floor{X/b}-2$.
Two differences with the same index are less than $b$ apart.

Within one group the sums must be separated by at least $b$
modulo $2X$. Indeed for the difference between two lifts,
\[
 |\Delta s|+|\Delta t|=
 \max\{|\Delta s+\Delta t|,|\Delta s-\Delta t|\}.
\]
We can adjust the sum by any multiple of $2X$ while keeping the
difference fixed. A smaller circular distance between sums would
contradict Lemma~\ref{lem:separation}. At most $\floor{2X/b}$ sums
fit around the circle in each of at most $\floor{X/b}-1$ groups.
Divide by two for the two orders of each mark.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round]
 \begin{scope}[x=.60cm,y=.60cm]
  \fill[accent!14] (0,0) -- (1,0) -- (6.5,5.5) -- (6.5,6.5)
     -- (5.5,6.5) -- (0,1) -- cycle
     (0,5.5) -- (0,6.5) -- (1,6.5) -- cycle
     (5.5,0) -- (6.5,0) -- (6.5,1) -- cycle;
  \draw[accent,dashed] (0,0) -- (6.5,6.5);
  \draw[ink!70] (0,0) rectangle (6.5,6.5);
  \node[below left] at (0,0) {$0$};
  \node[below] at (6.5,0) {$X$};
  \node[left] at (0,6.5) {$X$};
  \node[below] at (3.25,0) {$s$};
  \node[left] at (0,3.25) {$t$};
  \foreach \s/\t in {2/.7,2.5/1.2,4.5/3.2,5.6/2.9}{
   \foreach \a/\d in {\s/\t,\t/\s}
    \draw[ink!65,fill=ink!7] (\a,\d) ++(0,.5) -- ++(.5,-.5)
      -- ++(-.5,-.5) -- ++(-.5,.5) -- cycle;
   \fill[ink] (\s,\t) circle[radius=2pt];
   \draw[ink,fill=white,thick] (\t,\s) circle[radius=1.8pt];}
 \end{scope}
 \draw[thick,-{Stealth}] (4.32,1.95) -- (5.60,1.95)
   node[midway,above] {lift};
 \begin{scope}[xshift=6.93cm,x=.56cm,y=.86cm]
  \fill[ink!7] (0,0) rectangle (13,1) (0,2) rectangle (13,3)
               (0,4) rectangle (13,4.5);
  \foreach \y in {1,2,3,4} \draw[ink!35] (0,\y) -- (13,\y);
  \draw[ink!70] (0,0) rectangle (13,4.5);
  \node[left] at (0,0) {$b$};
  \node[left] at (0,1) {$2b$};
  \node[left] at (0,2.25) {$s-t$};
  \node[left] at (0,4.5) {$X-b$};
  \node[below] at (0,0) {$0$};
  \node[below] at (6.5,0) {$s+t$};
  \node[below] at (13,0) {$2X$};
  \foreach \s/\t in {2/.7,2.5/1.2,4.5/3.2,5.6/2.9}{
   \fill[ink] ({\s+\t},{\s-\t-1}) circle[radius=2pt];
   \draw[ink,fill=white,thick] ({mod(\s+\t+6.5,13)},{5.5-\s+\t})
     circle[radius=1.8pt];}
  \draw[accent,thin] (2.7,.16) -- (2.7,-.26) (3.7,.16) -- (3.7,-.26)
     (2.7,-.16) -- (3.7,-.16) node[midway,below,inner sep=1pt] {$b$};
 \end{scope}
\end{tikzpicture}
\caption{Ordered marks on the parameter torus, with opposite sides
of the square identified. Solid and open dots show the two orders.
The shaded band about the diagonal excludes marks, and the diamonds
of radius $b/2$ have disjoint interiors. In the new coordinates
(right), sums in each horizontal group are separated by at least
$b$ on a circle of circumference $2X$.}\label{fig:packing}
\end{figure}

Let $m$ count the inner visits and $n=\max_i n_i$, using zero for
the empty list. When $n\le1$ select no visit. By Lemmas~\ref{lem:self},
\ref{lem:pairs} and \ref{lem:packing},
\begin{equation}\label{eq:uncompressed}
 i(\eta)\le K_b(L)+\sum_i\min(1,J_i)+\sum_{i<j}E_{ij}.
\end{equation}
When $n\ge2$ choose $I$ attaining $n$. Then
$t_I\ge2\arsinh(nh)>b$ by \eqref{eq:cap}. At most $m-1$ potential
marks were omitted, so
\begin{equation}\label{eq:compressed}
 i(\eta)\le K_b\big(L-2\arsinh(nh)+b\big)
           +m-1+\sum_i\min(n,J_i)+\sum_{i<j}E_{ij}.
\end{equation}
Here $K_b$ is nondecreasing. These two estimates will exclude
every list of visit lengths consistent with \eqref{eq:counter}.

\section{An interval calculation for the visit lengths}\label{sec:interval}

It remains to show that some choice of inner level makes the
crossing bound strictly less than $k$. We do this for all possible
lists of outer lengths at once, extending a list only when the
estimates force another visit.

\begin{proposition}\label{prop:large}
There is no counterexample for $60\le k\le1750$.
\end{proposition}
\begin{proof}
Consider a finite ordered list of outer lengths
$T_1\ge T_2\ge\cdots>0$ with sum at most $L$. We now index the
whole list of outer visits, applying \eqref{eq:uncompressed} and
\eqref{eq:compressed} to the sublist reaching a chosen inner level.
For each consecutive band $k_-\le k\le k_+$ use an upper bound
$\bar L$ on $L_{k_+}$ and use $k_+$ in \eqref{eq:cap}. It suffices
to find a level for which both estimates, for every relevant $n$,
are strictly below $k_-$. We choose among $h=0.66,0.68,\ldots,0.98$
according to the list.

\smallskip\noindent\textit{Covering lists of arbitrary length.}
We organize the calculation as a tree. Each node specifies a box
of lower and upper bounds on a prefix of the list, with no restriction
on the number of remaining entries. Starting with the empty prefix
at the root, subtract the sum of the current lower bounds from
$\bar L$ to obtain the residual budget $D$. Tighten each upper
bound by its own lower bound plus $D$ and by all preceding upper
bounds. If any upper bound falls below its lower bound, the box
is empty.

For each level let $B$ be the lower bound on $2\arcosh(1/h)$
specified below. Test the indices whose upper lengths are at least
$B$, evaluating the bounds at those upper lengths. If no unlisted
visit reaches the inner level, \eqref{eq:ratio} ensures that we
have included every required visit. For fixed $n$, the estimates
are nondecreasing in the ordered
lengths since $f,U,V$ are nondecreasing, and adding indices can
only increase the estimates. When an extra index is
below the true threshold, take the square root of the positive
part in $f$. The test evaluates \eqref{eq:uncompressed} and every
instance of \eqref{eq:compressed} for $2\le n\le\max J_i$, taking
the maximum to be zero for no indices. Even if upper bounds coincide,
the two arguments in \eqref{eq:excess} retain their order.

If the test at a level succeeds, a counterexample must have a
qualifying visit beyond the prefix. Hence the next list entry exists
and is at least $B$, even if that next entry itself misses the
inner cylinder. Its upper bound is the lesser of $D$ and the
previous upper length, or $\bar L$ at the root. Using the first
successful level in increasing order, reject the box if the extension
is impossible and otherwise recurse with this additional entry.

If no level succeeds for the prefix, bisect a widest interval,
choosing the last in a tie. Round the midpoint down in integer
length units and keep both closed halves. In the upper half,
the ordering lets us raise every earlier lower bound to at least
the midpoint.
An unhandled empty prefix or a widest interval of less than two
units here fails the verification. Thus induction on the finite
tree actually traversed proves coverage of arbitrary real lists,
without a bound assumed on their size.

\smallskip\noindent\textit{Directed rounding.}
The lengths themselves remain real. We express their bounds in
units of $1/S$ with $S=10^4$ and scale function values by
$R=10^{10}$. For $0\le u\le10$
sum $31$ even terms for $\cosh u$ or $31$ odd terms for $\sinh u$,
rounding down each scaled term separately. The scaled tail costs
less than one unit since
\[
 R\frac{10^{62}}{62!}\frac{63}{63-10}<1 .
\]
Thus the integer sum and that sum plus $32$ enclose the scaled
function value. The computation checks the domain and this tail
inequality. Binary searches make the following choices on the
length grid.
\begin{itemize}
\item Choose $\bar L$ with lower bound for $\cosh(\bar L/2)$
at least $2k_++1$.
\item Choose $B$ with $h\cosh(B/2)\le1$ and $b$ with
$\sinh(b/2)\le h$, using upper function bounds.
\item In \eqref{eq:compressed} use a lower bound for
$2\arsinh(nh)$ by checking the corresponding upper bound on
$\sinh$. In particular, if this lower bound is $l$, use
$\max(0,\bar L-\max(0,l-b))$ as an upper bound on the compressed
circumference for feasible $n$.
\end{itemize}
For $f(T)^2$ use the upper bound on $\cosh(T/2)$, round down the
subtracted term $1/h^2$ at scale $R^2$ and clip at zero. Integer
square root and floor division by $R$ give an upper bound on
$\floor{f(T)}$. For the winding sums round each scaled $V,U$
\emph{up} before adding, then take the integer floor in
\eqref{eq:excess}. In particular for an integer radicand $A$ and
positive integer divisor $d$, the code uses
$1+\floor{\floor{\sqrt A}/d}$ as an upper bound for
$\sqrt A/d$. All remaining operations are integer comparisons,
products and divisions with directed rounding.

\smallskip\noindent\textit{Finite result.}
The first ten bands are the singletons $60,\ldots,69$. The
successive right endpoints of the remaining bands are
\[
\begin{gathered}
 72,75,80,87,95,110,130,160,195,245,\\
 307,385,482,603,755,945,1182,1478,1750 .
\end{gathered}
\]
The computation in \code{verify\_packing.py} visits $10406$ boxes
in the $29$ bands, including $2887$ for $k=60$. Since every branch
terminates by exclusion, no list can give $i(\eta)\ge k$ as in
\eqref{eq:counter}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:cork} gives the upper bound with exactly $k$
crossings. For the lower bound use Yamada \cite{Yamada} at $k=1$
and Shen \cite[Theorem~1.2]{ShenTwo} at $k=2$. For $k>1750$ let
$N=i(\gamma)\ge k$ be the actual crossing count of a competitor.
Since $N>1750$, Shen's Theorem~1.3 \cite{Shen} applied at $N$ gives
$\ell_X(\gamma)\ge E_N=L_N\ge L_k$. Taking the infimum over these
competitors gives $M_k\ge L_k$.

A shorter example in the remaining range would give \eqref{eq:counter} by
Lemma~\ref{lem:area}. Proposition~\ref{prop:one} and
Section~\ref{sec:flux} exclude $3\le k\le19$.
Propositions~\ref{prop:middle} and \ref{prop:large} exclude
$20\le k\le59$ and $60\le k\le1750$, respectively.
\end{proof}

\newpage
\section{Comparison with Shen's cutoff}\label{sec:overlap}

To identify the overlap with our calculation, we examine the
numerical cutoffs in Shen's proof \cite[\S5]{Shen}. His Theorem~1.3
states $k>1750$, but taking the geometric estimates there as given,
the same argument also reaches $1725\le k\le1750$. This observation
is independent of the proof above.

Write $N\ge k$ for the actual crossing count of a putative minimizer
of length $L<L_k$ in that argument. The large-$L$ contradictions
$4N+2\le e^{L/2}$ still apply since $e^{L/2}<4k+2$. For the other
branches, substitute the indicated length cutoffs into the displayed
estimates in \cite[\S5]{Shen}.
\begin{itemize}
\item In the zero-visit case and part~(1) of Theorem~5.2 the bounds
at $17$, $17.2$, $17.7$ and $17$, respectively, are below $1419$.
In part~(2) the bound
$\max(4.454L^2+4e^{L/4},5.5L^2)$ is below $1730$ at $17.7$.
For $k=1725,1726$ use $e^{L/2}<4k+2$ to get $L<17.681$, giving
a bound below $1725$. For $1727\le k\le1729$ use $L<17.684$,
giving a bound below $1727$.
\item In Theorems~5.3 and~5.4 the bounds at the stated cutoffs
$17.7$ and, where applicable, $16.7$ are below $1497$ and $1711$,
respectively. For instance, the expression
$110+(3/16)e^{L/2}+(L-6\log 2)e^{L/4}/3.86$ in the three-visit
case is below $1711$ at $17.7$.
\item The numerical step in Theorem~5.5 for the one-visit case
with short return still gives $L_k/(k-50)<18/(1725-50)<0.011$.
In Theorem~5.7 the bound at $14$ is below $1553$. For the long
return use $25+0.244(4k+2)<k$ and $2.2L^2+2.1L+2<753$ since
$L<18$.
\end{itemize}
These comparisons follow using $\log2>0.693$, $\sqrt2>1.41$ and
the series for $e^x$ through degree $60$ with remainder at most
$(x^{61}/61!)\,62/(62-x)$ for $0\le x\le10$.

\section{Computer-assisted verification}\label{sec:replay}

We explain how to replay the Lean proofs and the separate integer
calculations using the code and certificates in the companion
archive \texttt{\deposit}. The paper supplies the surface reduction, the
interpretation of words and crossings, the marking, the dual arc
counts and the geometric hypotheses of the collar and packing
estimates.

\subsection{Lean certificates}
In \code{Census.lean}, \code{passages} reads the word and its reverse.
At each step a cyclic shift moves the entering turn to the end of the
bit sequence, giving the outgoing integer of Section~\ref{sec:cross}.
The function \code{orderedCrossings} then counts the indicated inversions.
Sphere blocks store $a-1,d-1$. A torus block stores $n-1$ and a
Boolean specifying $s=2$, so an even stored index is an odd gap.
The depth tests and the crossing inequalities for $D=78$ are checked
by kernel reduction, splitting the torus calculation into branches.
The induction \code{scan\_sound} uses prefix monotonicity and the
coverage of the option lists to prove the arbitrary-word bounds
\code{sphere\_trace\_bound} and \code{torus\_trace\_bound}.
The files \code{ReturnBounds.lean} and \code{LengthBounds.lean}
prove the scalar recurrences' lower bounds, identify the conjugated
products and compare traces for arbitrary block lists.

The area certificates start from the perimeter, flux and incidence
inequalities. In particular \code{filling\_bound} and
\code{face\_length} give the two numerical exclusions of
Section~\ref{sec:flux}. For Sections~\ref{sec:annuli} and
\ref{sec:long}, Lean checks the width inequalities from the visit
formulas, the finite implications for annuli, the third-side saving,
the group inequalities and the resulting contradictions from the
rank and length bounds. For Sections~\ref{sec:visits}--\ref{sec:interval}
it checks the winding and return inequalities, the packing bound
\code{parameter\_packing} given the separation hypotheses, and the
two error estimates for the rounded Taylor sums. The README gives
the file names and replay instructions.

\newpage
\subsection{Exact integer calculations}
The enumeration for $D=238$ in \code{verify\_middle.py} implements
the extension rules of Lemma~\ref{lem:finite}. At each closed prefix
it compares the binary turn count with a second calculation using
geodesic axes. For $D=78$, \code{verify\_census.py} uses fixed
block lists for the latter calculation. It suffices to take
$ad\le75$ on the sphere and $n\le78$ on the torus, since individual
block traces are $2+ad$ and at least $n-1$, respectively.

The second calculation counts transverse crossings directly in
the two ideal triangles. Set every shear factor to one, which preserves
the intersection numbers. At each passage through a
triangle, cyclically rotate the product to begin at its entering edge.
Use powers of $z\mapsto(z-1)/z$ to put all passages through the same
triangle in a common frame with vertices $0,1,\infty$. The exponent
is the entering label, negated at vertex one on the sphere, since
this map cycles the three sides. The axis of a
matrix $\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
has equation
\[
                  c(X^2+Y^2)+(d-a)X-b=0.
\]
For each pair solve the two linear equations for $X$ and
$R=X^2+Y^2$. A unique solution contributes when
$R>X^2$, $0\le X\le1$ and $R\ge X$. Count two in the interior
and one on the boundary, since a boundary crossing is seen from both
incident triangles. Coincident axes, which can occur for proper
powers in the search, contribute zero. This computes the ordered
count using integer arithmetic after clearing denominators.
In addition the sphere
cycle $10(20)^k$ starting at vertex zero, with cyclic turn product
$U^2V^{2k}$, gives the corkscrew counts $C=2k$ and traces $4k+2$
for $3\le k\le59$.

The interval proof in \code{verify\_packing.py} recomputes the tree
described in Section~\ref{sec:interval}. Both this search and the
enumeration to $238$ use Python's arbitrary-precision integers.
Their coverage arguments are in the paper. Neither calculation
depends on floating-point rounding.

\subsection{Replay}
Use Lean and Mathlib both at version 4.34.1 and Python~3.9 or later.
After configuring the compiled libraries as described in
\code{code/README.md}, run \code{./verify.sh} in the \code{code}
directory.
The script rebuilds the certificates and runs the integer calculations.
The printed axiom sets are subsets of \code{propext},
\code{Classical.choice} and \code{Quot.sound}. The controls include
shortened searches, omission of boundary crossings and removal of
the compression in \eqref{eq:compressed}.

\section*{AI declaration}
The author chose the problem, set the target statement and the
standards of verification, and directed the research. AI systems
contributed substantially to the development of the proofs and code,
independent review, literature search and drafting. The computational
certificates can be replayed as described in Section~\ref{sec:replay}.
The author takes full responsibility for the content of this paper.

\end{document}